\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{mainprop}[maintheorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Kind}{K_3^{\rm ind}}

\begin{document}
\title[The relative Bloch map and Suslin's projection]{The relative Bloch map and Suslin's projection on indecomposable \texorpdfstring{$K_3$}{K3}}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\hypersetup{pdftitle={The relative Bloch map and Suslin's projection on indecomposable K3},pdfauthor={Vedran Menđušić and Santiago Pineda Montoya}}
\date{28 December 2026}
\begin{abstract}
Two maps relate the Bloch group of a field to its indecomposable
third $K$-group. We prove that the relative map of Burns, de Jeu and
Gangl inverts Suslin's projection up to a single sign over every
infinite field, after passage to the modified Bloch group and removal
of torsion. This gives an integral isomorphism on these quotients,
proving Conjecture~3.33 of Burns, de Jeu, Gangl, Rahm and Yasaki
and answering their Remark~3.34 in every characteristic. We construct
two cohomology classes on ordered frames over $\operatorname{Spec}\Z$.
A calculation on a commuting pair determines their ratio in degree
two, and evaluation on the same three-cycles identifies the maps on
$K_3$. We also prove that the two relative products agree rationally
at each finite set of punctures when the right factor is a constant
unit. With Suslin's order fixed, the choice of relative sign giving
$+i$ times the Bloch--Wigner sum in the Beilinson regulator makes
the composite the identity.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:questions}
There are two ways to pass between dilogarithm symbols and the
indecomposable third $K$-group of a field. Suslin starts with a
$K$-class and reads symbols from ordered configurations of points on
the projective line. The relative construction of Burns, de Jeu and
Gangl goes in the other direction. It starts with a symbol, removes
a point from a line with two marked ends and prescribes a residue
at the missing point. What happens to a $K$-class when one performs
these two operations in succession?

Burns, de Jeu, Gangl, Rahm and Yasaki distinguish two questions
\cite[(3.32), Conj.~3.33 and Rem.~3.34]{D}. For a number field, does
the relative construction reach every integral class modulo torsion?
For an arbitrary infinite field, can one describe the composite
explicitly, with a single formula independent of the field?
The second question is stronger even over number fields. For instance,
the automorphism $(m,n)\mapsto(m+n,n)$ of $\Z^2$ is surjective, yet it
is not multiplication by a scalar. Our answer to both questions will
come from comparing the two constructions on the same ordered cycles.

\subsection{The maps and their domains}\label{sec:notation}
The distinction between symbols and cycles is important here. A
symbol usually has nonzero boundary. The relative construction takes
values in the desired $K$-group only after the boundaries of a sum
of symbols have been cancelled.

For any field $F$ put $F^\flat=F\setminus\{0,1\}$. Unless
otherwise specified, $F$ will be infinite. We write $K_j$ for Quillen $K$-theory and $K_j^M$ for Milnor
$K$-theory. For an abelian group $M$ write $M_{\rm tors}$ for its
torsion subgroup, $M_{\rm tf}=M/M_{\rm tors}$ and
$M_\Q=M\otimes_{\Z}\Q$. We use the natural product map from
Milnor to Quillen $K$-theory to form
\[
 \Kind(F)=K_3(F)/\operatorname{im}\big(K_3^M(F)\to K_3(F)\big),
 \qquad \mathcal K(F)=\Kind(F)_{\rm tf}.
\]
A unit $a$ represents the class $[a]_1$ in $K_1$ and a product of
unit classes is written $\{a_1,\ldots,a_j\}$. We use additive
notation for units inside tensor and exterior products, often
suppressing the map to the tensor factors.

For $x\in F^\flat$ let $[x]$ denote a formal Bloch symbol. The
pre-Bloch group $\mathfrak p(F)$ is the free abelian group on
these symbols modulo the following relation for distinct
$x,y\in F^\flat$. With $h=y/x$ and $v=(1-x)/(1-y)$ it reads
\begin{equation}\label{eq:fiveintro}
 [x]-[y]+[h]-[hv]+[v]=0.
\end{equation}
Write $(F^\times\otimes F^\times)_{\rm as}$ for the quotient by
all $a\otimes b+b\otimes a$, with tensors over $\Z$. The ordinary
Bloch group $B(F)$ is the kernel of
\[
 \partial_{\rm B}:\mathfrak p(F)\longrightarrow
 (F^\times\otimes F^\times)_{\rm as},\qquad [x]\longmapsto x\otimes(1-x).
\]
In particular a diagonal tensor in this target is killed by two,
a distinction that will matter in the rank-one example of
Appendix~\ref{sec:arith}.

For the modified presentation of \cite[Lemma~3.17]{D}, take the
further quotient of $\mathfrak p(F)$ by
$[x]+[x^{-1}]=[x]+[1-x]=0$. Its five-term relation agrees with
\cite[(3.18)]{D} since $-[v^{-1}]+[(hv)^{-1}]=-[hv]+[v]$ in
this quotient. Write
\[
 \widetilde{\bigwedge}^{2}F^\times
 =(F^\times\otimes_\Z F^\times)/
   \langle(-a)\otimes a:a\in F^\times\rangle .
\]
The modified Bloch group $\overline B(F)$ is the kernel of the
boundary $[x]\mapsto(1-x)\mathbin{\widetilde\wedge}x$ from the
modified presentation to this group. Put
$\Lambda(F)=B(F)_{\rm tf}$ and
$\overline\Lambda(F)=\overline B(F)_{\rm tf}$.

Three homomorphisms will be used throughout. The map
$q_F:\Lambda(F)\to\overline\Lambda(F)$ imposes the extra relations
without changing the arguments of the symbols. Before passing to
torsion-free quotients the corresponding map is surjective with kernel
generated by $c_F=[x]+[1-x]$, killed by six \cite[Thm.~3.23]{D}.
The relative map $\psi_{F,\rm tf}:\overline\Lambda(F)\to\mathcal K(F)$
is the one induced by the construction of Burns, de Jeu and Gangl
\cite[Thm.~4.1]{BDG}, in the notation of
\cite[Thms.~3.4 and 3.25, (3.32)]{D}. We fix the localization and
suspension conventions simultaneously for all fields.

Finally $s_F:\mathcal K(F)\to\Lambda(F)$ is induced by Suslin's
projection \cite[p.~237, Thm.~5.2]{Su}. For the group $\mu(F)$ of
roots of unity put $\mathcal T_F=\operatorname{Tor}_1^\Z(\mu(F),\mu(F))$.
Before removal of torsion Suslin's surjection has kernel $\mathcal T_F$
in characteristic two and an extension of $\mathcal T_F$ by $\Z/2$
otherwise \cite[(3.22)]{D}. Both kernels discussed above are torsion.
Indeed, for any surjection with torsion kernel, if a multiple of the
image of $x$ vanishes, the same multiple of $x$ lies in the kernel
and is killed by a further positive integer. Thus $s_F$ and $q_F$
are integral isomorphisms on the indicated quotients.

We can now display the composite in the order in which it acts,
\[
 \mathcal K(F)\xrightarrow{s_F}\Lambda(F)
 \xrightarrow{q_F}\overline\Lambda(F)
 \xrightarrow{\psi_{F,\rm tf}}\mathcal K(F).
\]
Write $P_F=\psi_{F,\rm tf}q_F$ and $A_F=P_Fs_F$.
The only map whose image is still at issue is the relative arrow.
Determining $A_F$ will identify that arrow itself.

\subsection{Main results}\label{sec:main}
The first result computes the action on an arbitrary class. The
order of the quantifiers matters. Once we choose signs for localization and suspension,
the same scalar must work even for fields of different
characteristics.

\begin{maintheorem}\label{ma}
There exists $\epsilon\in\{1,-1\}$ independent of $F$ such that
\[
             \psi_{F,\rm tf}q_F s_F=\epsilon\,\mathrm{id}_{\mathcal K(F)}
\]
for every infinite field $F$. This holds in every characteristic.
For finite fields the groups modulo torsion in the convention of
\cite[\S3.5]{D} are zero.
\end{maintheorem}

For a number field, the image of the relative map was already known
to have finite index. Theorem~\ref{ma} determines this index without
choosing any generators. Composing on the right with the inverse of
$q_Fs_F$ gives the promised description in terms of ordered symbols.

\begin{maincorollary}\label{mb}
For every infinite field $F$, the relative map is an integral
isomorphism with inverse
\[
 \psi_{F,\rm tf}:\overline\Lambda(F)\xrightarrow{\ \sim\ }\mathcal K(F),
 \qquad \psi_{F,\rm tf}^{-1}=\epsilon\,q_Fs_F .
\]
In particular Conjecture~3.33 of \cite{D} holds for number fields.
For any finite extension of infinite fields, transporting the
$K$-theory transfer through $\psi_{F,\rm tf}$ or through
$(q_Fs_F)^{-1}$ gives the same map on the modified groups modulo torsion.
\end{maincorollary}

Section~\ref{sec:end} proves the comparison and its integral consequence.
Section~\ref{sec:transfer} verifies descent of transfer to indecomposables.
To isolate what is needed in the comparison, consider the line on which
the relative symbols are constructed. For a scheme $Y$ and a closed
subscheme $Z$, write $K_j(Y,Z)$ for the $j$th homotopy group of the
homotopy fibre of restriction $K(Y)\to K(Z)$. For a finite set
$S\subset F^\flat$ put
\[
 U_S=\mathbb P^1_F\setminus(\{1\}\cup S),\qquad Z_0=\{0,\infty\}.
\]
There are two ways to multiply a relative class by a constant unit.
Let $\Pi$ denote the mapping-cone product of
\cite[proof of Thm.~4.1]{BDG} and $\Pi'$ the product induced on the
fibre of the diagram of tensor products. Both put the relative
variable first. Their agreement after allowing more punctures
suffices for Theorem~\ref{ma}. A difference at a fixed set of
punctures could nevertheless disappear under this passage, as the
example at the end of Appendix~\ref{sec:fixed} illustrates.

\begin{mainprop}[Constant right factor]\label{mc}
For every field $F$, every finite $S\subset F^\flat$ and the same
boundary convention for both products, with loop parameter first,
\[
 \Pi(\xi,[z]_1)=\Pi'(\xi,[z]_1)
 \quad\text{in }K_2(U_S,Z_0)_\Q
 \qquad(\xi\in K_1(U_S,Z_0)_\Q,\ z\in F^\times).
\]
\end{mainprop}

Appendix~\ref{sec:fixed} proves Proposition~\ref{mc} without
enlarging $S$. The last question concerns the sign left in
Theorem~\ref{ma}. A number field with a nonzero regulator can
distinguish the two choices, provided that the order of the four
points and the regulator coordinate have both been fixed.

Write $D$ for the Bloch--Wigner dilogarithm,
\[
 D(a)=\operatorname{Im}\operatorname{Li}_2(a)+\arg(1-a)\log|a|
 \qquad (a\in\mathbb C\setminus\{0,1\}),
\]
with continuous extension across the branch cut. For an embedding
$\sigma:F\hookrightarrow\mathbb C$ of a number field and a cycle
$b=\sum n_a[a]$, put $D_\sigma(b)=\sum n_aD(\sigma a)$.
The five-term identity and torsion-freeness of $\mathbb R$ make
this a function on $\Lambda(F)$. Write $\operatorname{reg}^T_{2,\sigma}$
for the weight-two Beilinson Chern character in the conventions of
\cite[\S4]{Tamme}, with values in $i\mathbb R$.

\begin{maincorollary}[Ordered normalization]\label{md}
Use the projective order $(0,\infty,1,a)\mapsto[a]$ for $s_F$.
Exactly one of the two universal choices of sign for $P_F$ satisfies
\[
 \operatorname{reg}^{T}_{2,\sigma}(P_F b)=+iD_\sigma(b)
\]
for every number field $F$, every embedding $\sigma$ and every
$b\in\Lambda(F)$. With that choice, for every infinite field,
\[
 P_Fs_F=\mathrm{id}_{\mathcal K(F)},\qquad
 \psi_{F,\rm tf}^{-1}=q_Fs_F .
\]
\end{maincorollary}

Appendix~\ref{sec:sign} first computes the regulator on the
Suslin side, independently of the relative arrow. Only then does
it select the sign of the latter. This order of proof distinguishes
the geometric orientation calculation from the choice of convention.

\subsection{Previous results and the comparison problem}
The integral index and the identification of the map have different
histories. The construction of the relative homomorphism and its
injectivity modulo torsion for number fields are due to
\cite{BDG,D}. In particular, \cite[\S6]{D} verifies the conjecture
for imaginary quadratic fields of discriminant greater than $-1000$.
Huang \cite{Huang} constructs full-rank subgroups for fields with
complex multiplication by a geometric method. Full rank still allows
a proper sublattice. Even when the index is one, the example in the
opening discussion explains why the composite must
be calculated.

Suslin's exact sequence supplies the abstract comparison modulo
torsion. Zickert's result \cite[Lemma~7.10 and Thm.~7.13]{Zick}
concerns the extended Bloch group, with an isomorphism there for
free fields admitting a complex embedding. The regulator interpretation
of the Bloch--Wigner cocycle goes back to Bloch and Wigner
\cite[\S\S3--4, Lemma~4.1 and Thm.~4.2]{Hain}. Our problem is to
identify the particular relative operation in \cite[(4.2)--(4.5)]{BDG}
on the ordered configurations of \cite{Su}.

The key point is that the comparison can be made before choosing
a field. A class over the integers records the prescribed residue,
and a second class records the standard two-dimensional representation.
They belong to the same one-dimensional space after removal of the
rank component. Evaluating them in degree two determines their ratio.
Evaluating them in degree three brings back the two maps on
$K_3^{\rm ind}$. The next section locates these two evaluations in
the proof and explains why the supplementary arguments can be read
independently.

\section{Proof strategy and dependencies}\label{sec:strategy}
The two maps have different sources of normalization. The relative
map is fixed by a residue on a punctured line, while the homology
map uses the standard representation and the ordered projective
configuration. We retain both normalizations in one coefficient
complex. We use the determinant part of the weight-two construction
of Goncharov and Kislinskyi \cite[\S3]{GK}. What must be proved
here is that the lift of its boundary is the specified relative
operation and that its coefficient against the standard representation
is a unit.

A single ordered list of matrices carries both types of information.
Its first columns give points on the projective line, while successive
changes of frame give a chain for the general linear group. The
coefficient complex retains the boundary of a symbol in degree two
and the indecomposable class of a cycle in degree three. This is why
one can determine a coefficient on a square made of two triangles
and then use it on tetrahedra. The square must measure classes that
are already proportional over the integral base. A calculation over
one field alone could not ensure this proportionality over another.

\begin{center}
\begin{tikzpicture}[>=Stealth,
 every node/.style={draw,rounded corners=1.5pt,align=center,font=\small,
 minimum height=10mm,text width=3.90cm,inner sep=3pt},
 ext/.style={draw=citeblue,dashed},main/.style={thick,fill=black!6}]
\node[ext] (rel) at (-4.65,0) {Relative class\\\cite{D,BDG}};
\node[ext] (kt) at (0,0) {Products and localization\\\cite{BGT,We}};
\node[ext] (sus) at (4.65,0) {Stable projection\\\cite{Su,HT}};
\node (co) at (0,-1.60) {Coefficient complex\\Lemma~\ref{lem:coeff}};
\node (pr) at (-4.65,-3.2) {Relative comparison\\Proposition~\ref{prop:ordinaryBDG}};
\node (fr) at (0,-3.2) {Reduced line\\Theorem~\ref{th:line}};
\node (st) at (4.65,-3.2) {Ordered three-cycles\\Lemmas~\ref{lem:taut}, \ref{lem:sus}};
\node (tor) at (0,-4.8) {Commuting square\\Prop.~\ref{prop:torus} or~\ref{prop:coordinate}};
\node[main] (res) at (0,-6.45) {One sign\\Theorem~\ref{ma}};
\node[main] (endd) at (4.65,-6.45) {Integral isomorphism\\Corollary~\ref{mb}};
\draw[->] (kt)--(co); \draw[->] (rel)--(pr); \draw[->] (sus)--(st);
\draw[->] (co)--(pr); \draw[->] (co)--(fr); \draw[->] (co)--(st);
\draw[->] (fr)--(tor); \draw[->] (tor)--(res);
\draw[->] (pr)|-(res);
\draw[->] (st.south)--(4.65,-5.48)--(1.6,-5.48)--(res.north east);
\draw[->] (res)--(endd);
\end{tikzpicture}
\end{center}
Dashed boxes are inputs from the literature. Shaded boxes give the
main conclusions. Lemmas~\ref{lem:ore} and~\ref{lem:obar} enter the
coefficient calculation, and Lemmas~\ref{lem:osupport} and
\ref{lem:olambda} supply the relative comparison. The additional
calculation in Appendix~\ref{sec:Steinberg-defect} gives a second
route from the two universal classes to their equality up to sign.
Neither route requires a regulator or a special-value conjecture.

There is also a finite version of the argument. Proposition~\ref{prop:skel}
uses only simplicial degrees zero through three and a pair of residues.
On this space one may compare evaluations in degree two by
Proposition~\ref{prop:coordinate}, or in degree three by a single
number field as in Appendix~\ref{sec:arith}. These are alternatives.
In particular the proof of the reduced line does not assume that
the relative map is onto.

\begin{center}
\begin{tikzpicture}[>=Stealth,
 every node/.style={draw,rounded corners=1.5pt,align=center,font=\small,
 minimum height=10mm,text width=4.00cm,inner sep=3pt},
 ext/.style={draw=citeblue,dashed},main/.style={thick,fill=black!6}]
\node[ext] (laur) at (-4.85,0) {Laurent splitting\\\cite[V, \S6]{We}};
\node[ext] (reg) at (0,0) {Regulator form\\\cite[\S4]{Tamme}};
\node (ord) at (4.85,0) {Ordered cycles\\Lemma~\ref{lem:sus}};
\node (aux) at (-4.85,-1.65) {Auxiliary pair\\Appendix~\ref{sec:fixed}};
\node (vol) at (0,-1.65) {Signed volume\\Proposition~\ref{prop:sign}};
\node (prism) at (4.85,-1.65) {Mixed vertices\\prism in \ref{prop:borel}};
\node[main] (stage) at (-4.85,-3.30) {Fixed punctures\\Proposition~\ref{mc}};
\node (id) at (0,-3.30) {Regulator of $s_F^{-1}$\\over number fields};
\node[main] (uniform) at (4.85,-3.30) {Uniformity\\Theorem~\ref{ma}};
\node[main] (sign) at (2.425,-4.95) {Positive sign\\Corollary~\ref{md}};
\draw[->] (laur)--(aux); \draw[->] (aux)--(stage);
\draw[->] (reg)--(vol); \draw[->] (prism)--(vol);
\draw[->] (ord)--(vol); \draw[->] (vol)--(id);
\draw[->] (id)--(sign); \draw[->] (uniform)--(sign);
\end{tikzpicture}
\end{center}
The left column uses the common endpoint convention of
Section~\ref{sec:prod}. On the right only the prism identity from
Appendix~\ref{sec:arith} enters the volume calculation. Alternatively,
Proposition~\ref{prop:borel} supplies the number-field comparison
without the universal coefficient complex. In that argument
Lemma~\ref{lem:minus3} determines the absolute coefficient.

\subsection{A guide to the notation}\label{sec:guide}
The following list records the objects that persist across sections.
The finite set $S$ indexes punctures on a line with marked endpoints.
The simplicial index $p$ specifies the length $p+1$ of a tuple of frames. Enlarging
a set of punctures and taking a face of a simplex are different
operations.

\begin{center}
\small
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}>{\raggedright\arraybackslash}p{.688\linewidth}@{}}
\toprule
Notation & Meaning and location of the construction\\
\midrule
$[a]$, $[a]_1$ & A Bloch symbol and the class of a unit in $K_1$, respectively, as in Section~\ref{sec:notation}.\\
$\Lambda(F),\overline\Lambda(F)$ & The ordinary and modified Bloch groups modulo torsion.\\
$\mathcal K(F), A_F$ & The indecomposable quotient modulo torsion and the endomorphism $\psi_{F,\rm tf}q_Fs_F$.\\
$U_S,Z_0$ & The punctured line and the ordered endpoints in Section~\ref{sec:orelative}.\\
$\Pi,\Pi'$ & Right multiplication in the cone and the diagram models, compared in Section~\ref{sec:prod} and Appendix~\ref{sec:fixed}.\\
$Y_p$ & The space of $p+1$ ordered frames modulo simultaneous left multiplication in Section~\ref{sec:frame}.\\
$V,W,T$ & Rational units, their exterior square and the group of lifts of exterior relations in Section~\ref{sec:ordinary}.\\
$A,\beta,\gamma$ & The coefficient complex and the two classes attached to the relative symbol and the standard representation in Sections~\ref{sec:frame} and~\ref{sec:taut}.\\
$D,D_\sigma$ & The Bloch--Wigner function and its sum on cycles under the embedding $\sigma$, as in Section~\ref{sec:main}.\\
\bottomrule
\end{tabular}
\end{center}
When a product of two units vanishes in $K_2$, the relative
symbol remembers a choice of null-homotopy for that product. Passing straight to the groups of $K$-classes would
forget this information. We therefore start with a product on a
diagram of complexes.

\section{A coefficient complex from ordinary \texorpdfstring{$K$}{K}-theory}
\label{sec:ordinary}
A Bloch symbol has a visible boundary, whereas the relative
construction assigns a $K$-class to a sum of symbols with cancelling
boundaries. We need a single object that records both pieces of
information. We construct a complex $A$ whose degree-one cohomology
on a field is rational indecomposable $K_3$ and whose degree-two cohomology
retains the full cup product in $K_2$. Retaining this product will
let us determine the coefficient of a map on three-cycles by
evaluating a two-cycle in Section~\ref{sec:torus}.

\subsection{Coefficients and products}
A choice made separately over each field could obscure the dependence
of the coefficient on the field. We therefore work on a category
containing both the universal parameter schemes and the field points
at which they will be evaluated.

All complexes have rational coefficients and cohomological grading.
We write $\mathsf J[k]^j=\mathsf J^{j+k}$ with differential $(-1)^k d_{\mathsf J}$ for a
shifted complex and $K_i(X)_{\Q}=K_i(X)\otimes_{\Z}\Q$. For an
affine scheme we also use its coordinate ring as the argument.
A unit $a$ gives a class $[a]_1$ in $K_1$ via the corresponding
automorphism of the trivial line. We abbreviate this class to $a$
in tensors and wedges of units. We reserve $[a]$ for the pre-Bloch symbol when
$a,1-a$ are units in a field. Brackets around chains or cocycles
stand for their homology or cohomology classes.

Use a small full category $\mathcal C$ of schemes obtained from
$\operatorname{Spec}\Z$ and spectra of fields by successive affine-line
extensions, each possibly punctured along finitely many pairwise disjoint
sections. Take all the objects needed below, enlarging the category for
any prescribed set of fields. All morphisms between the objects are allowed.
All objects are regular connected noetherian affines. We evaluate a disjoint
union of two copies of an object by taking the direct sum of its two values.

In particular we include $\Q$, $\Q(t)$, $\Q(x,y)$, the prime fields of the
fields being tested, $\Q(\sqrt{-3})$ for Appendix~\ref{sec:arith},
and every finite tower needed for the constructions.
A small category suffices for a prescribed finite list of such fields.

We use the presheaf $R$ of rational connective algebraic $K$-theory spectra
with $H^{-i}R(X)=K_i(X)_{\Q}$. The product throughout comes from tensor
product of projective modules, or equivalently of perfect complexes. We use
the multiplicative $K$-theory functor, so that the restrictions and products
are compatible on diagrams
\cite{Qui}, \cite[Thm.~1.13 and Cor.~1.15]{BGT}, \cite[IV, Thms.~4.6, 4.9 and \S8]{We}.
In particular the product of a relative class and a class pulled back from
the base is obtained by tensoring on the entire restriction diagram and
taking its fibre. We call this the diagram product. Its comparison
with the product of \cite{BDG} in the filtered colimit is made in
Section~\ref{sec:orelative}. On these affines
the category of projectives is split exact and extension of scalars
preserves its exact sequences and tensor product. The comparison with
perfect complexes uses the inclusion as complexes in degree zero, which
preserves that pairing. Kernels of surjections between finite
projectives are direct summands and hence projective. The comparison uses the split exact
category of projectives, the Gillet--Waldhausen theorem
\cite[V, Thm.~2.2]{We} and bounded projective models.
For example one may describe projectives by idempotent matrices.
Pullback acts entrywise, tensor product is given by Kronecker
product, and the symmetry is the natural permutation of factors.

To carry this product into a complex, let $h_X$ be the presheaf
represented by $X$ and $\Q[h_X]$ its objectwise free vector space.
Write $N(-)$ for the nerve of an ordinary category.
Let $\mathcal P=\operatorname{Fun}(\mathcal C^{op},\operatorname{Vect}_{\Q})$.
We use rational spectra as $H\Q$-modules, equivalently rational
complexes with their symmetric monoidal structure
\cite[Thm.~7.1.2.13]{HA}. For clarity the enhanced categories used here satisfy
\[
 D_\infty(\mathcal P)\simeq
 \operatorname{Fun}(N(\mathcal C^{op}),D_\infty(\Q)).
\]
Here $D_\infty$ denotes localization at quasi-isomorphisms before
passage to the homotopy category. Objectwise localization defines
the displayed functor. Evaluations are exact and preserve colimits
on both sides. On the left evaluation at $X$ has an exact right
adjoint sending $V_0$ to $Y\mapsto\prod_{\mathcal C(X,Y)}V_0$. Since evaluations detect equivalences,
the functor preserves colimits. The free presheaves $\Q[h_X]$
and their shifts are compact generators on the left and have the
same property on the right. Mapping out of a generator computes
evaluation by the two Yoneda formulas. Thus the comparison is fully
faithful on generators, hence on all objects by compact generation,
and its image generates under colimits. It is monoidal since tensor
products over $\Q$ are computed objectwise and preserve quasi-isomorphisms.
Truncations are objectwise. Fibres and tensor products are derived.
This passage to complexes keeps the product and the restriction
maps together, allowing us to form relative products on the same model.

\subsection{A natural representative of the binary product}
We make one choice on the entire category, including the schemes over
which symbols and products will be specialized. The category of rational
presheaves on a small category is Grothendieck abelian. Replace the
complex representing $R$ by a $K$-injective complex of presheaves, still
denoted $R$. The ordinary objectwise tensor over $\Q$ computes the
derived tensor even for unbounded complexes, since an acyclic complex
of vector spaces is contractible. Thus the binary operation on the
diagram is represented by a cochain map of presheaves
$\mu:R\otimes_{\Q} R\to R$, unique up to cochain homotopy in
presheaves \cite[Tags 079P and 070I]{Stacks}. The transposition $\tau$
includes the Koszul sign. Since the operation is commutative in the
derived category of diagrams, replacing $\mu$ by
$(\mu+\mu\tau)/2$ leaves its homotopy class unchanged and gives strict
symmetry. We need only this binary operation. Averaging takes
place in rational coefficients even in characteristic two.

To see why the diagram matters, consider the exact sequence of arrows
\[
 0\longrightarrow(0\to\Q)\longrightarrow
 (\Q\xrightarrow{1}\Q)\longrightarrow(\Q\to0)\longrightarrow0.
\]
It splits at each vertex. A section in the arrow category would
have to be the identity at the source and zero at the target, in
violation of the commutative square.

For example, let $Y\to X$ admit two disjoint sections. Write
$\rho:R(Y)\to R(X)\oplus R(X)$ for restriction along them. The
diagram product with a class from $X$ on the right is the composite
\[
 \operatorname{fib}(\rho)\otimes R(X)
 \simeq \operatorname{fib}(\rho\otimes 1)
 \longrightarrow \operatorname{fib}(\rho).
\]
The equivalence uses exactness of rational tensor product.
The last arrow is induced by multiplication on the source and
target of $\rho$, with the second input pulled back from $X$.
Both restriction of diagrams and the fibre construction preserve
homotopies. This retains the diagram product without independent
choices of null-homotopies at the endpoints. In particular, the homotopy used in symmetrizing is a single
homotopy of presheaves. Separate homotopies on individual objects
would be insufficient here.

Before truncating the product, we record how the groups change when
a section is removed from an affine line. This calculation controls
both the endpoint restrictions in Section~\ref{sec:orelative}
and the coefficients on the frame schemes in Section~\ref{sec:frame}.

\begin{lemma}\label{lem:ore}
For an object $X$ and $X'=\mathbb A^1_X\setminus\bigcup_i\{x=a_i\}$
as above there is a splitting
\[
 K_n(X')_{\Q}=K_n(X)_{\Q}\oplus
 \bigoplus_i [x-a_i]_1\cdot K_{n-1}(X)_{\Q}\qquad(n\geq0),
\]
where the negative group is zero. In particular $K_0(X)_{\Q}=\Q$ by
rank and $K_1(X)_{\Q}=\Gamma(X,\mathcal O_X^\times)\otimes\Q$ by
determinant. For every $X$ built by the stated operations from $\operatorname{Spec}\Z$ one has
$K_3(X)_{\Q}=K_1(X)_{\Q}\cdot K_2(X)_{\Q}$, where the product denotes
the span of products.
\end{lemma}
\begin{proof}
Let $\pi:X'\to X$ be the structure map. Localization,
d\'evissage and homotopy invariance identify the relevant segment
\cite[Ch.~V, \S\S4--7]{We} as
\[
 \bigoplus_i K_n(X)_\Q\longrightarrow K_n(X)_\Q
 \xrightarrow{\pi^*}K_n(X')_\Q
 \xrightarrow{(\partial_i)}\bigoplus_i K_{n-1}(X)_\Q .
\]
For $n\ge1$ the divisor of $x-a_i$ on $\mathbb A^1_X$ is the
$i$th section with multiplicity one. Its two-term resolution
therefore gives $\partial_j[x-a_i]_1=\pm\delta_{ij}$ in $K_0(X)_\Q$,
with $\delta_{ij}$ the Kronecker delta times the unit class.
For $b\in K_{n-1}(X)_\Q$ the projection formula gives
\[
 \partial_j([x-a_i]_1\cup\pi^* b)=\pm\delta_{ij}b
\]
with one divisor convention throughout. This splits the last map.
Applying the same formula in degree $n+1$ shows that the preceding
boundary is onto, so $\pi^*$ is injective even at $n=0$. In degree
zero the rightmost group vanishes by regularity.

At the bottom of each tower, fields and $\Z$ have $K_0$
given by rank and $K_1$ by determinant. The degree-zero calculation
propagates the rank assertion. The new degree-one summands are
generated by units. Thus the section of determinant taking a unit
to its $K_1$ class stays surjective, and is therefore an inverse. Finally $K_3(\Z)_{\Q}=0$ by localization,
finiteness for finite fields and Borel's rank formula for $\Q$ \cite[IV, Cor.~1.13 and Thm.~1.18]{We}.
Every new degree-three summand is a product as asserted.
\end{proof}

We discard rank in the two inputs to the binary product.
This leaves products of units and products of a unit with a $K_2$
class in the two highest degrees, exactly the terms needed for the
boundary of a symbol and the decomposable subgroup. Put
\[
 I=\tau_{\leq-1}R,\qquad
 \quad {\mathsf B}=I[-2],\quad E=R[-4],\quad
 M=({\mathsf B}\otimes_{\Q} {\mathsf B})_{\mathfrak S_2}.
\]
The good truncation $I$ agrees with $R$ below degree $-1$,
has $\ker(d_R^{-1})$ in degree $-1$ and vanishes above it.
Thus ${\mathsf B}^j=0$ for $j>1$. The subscript $\mathfrak S_2$ denotes
coinvariants under interchange of factors.
The interchange on the tensor product includes the grading sign.
Multiplication on $R$ after the two inclusions $I\to R$ gives
$m:M\to E$.
Write $V=K_1(-)_{\Q}$ and $W=\bigwedge^2_{\Q}V$. The
normalization of $m$ on $W$ will matter in the determinant calculation.

\begin{lemma}\label{lem:obar}
The complex $M$ lies in degrees $\leq2$ and $H^2M=W$.
On $H^2$, multiplication is ordinary cup product from the exterior
quotient. On $H^1$ its image is $K_1(-)_{\Q}\cdot K_2(-)_{\Q}$.
\end{lemma}
\begin{proof}
Each factor of $I\otimes_{\Q} I$ has homotopy in degrees at least one.
By the rational K\"unneth formula its homotopy groups in degrees two
and three are respectively $V\otimes_{\Q} V$ and
\[
 (V\otimes_{\Q} K_2(-)_{\Q})\oplus(K_2(-)_{\Q}\otimes_{\Q} V).
\]
Multiplication on this source is the original product.
Passage to
homotopy coinvariants computes ordinary coinvariants on rational homotopy
groups for a finite group, by averaging. On $\pi_2$ interchange is negative transposition, so the quotient
map is $a\otimes z\mapsto a\wedge z$. Multiplication factors through
this quotient with its original value on each tensor. Shifting by $[-4]$
gives the assertions.
\end{proof}

The factor $1/2$ in the averaging of cochain maps thus leaves the
cup value unchanged. We now record the kernel and cokernel of
multiplication in adjacent degrees of one complex.

\subsection{The coefficient complex and its cohomology}
We first take a fibre that records how a wedge becomes trivial
under cup product. We then retain the wedge itself as a boundary.
Our convention for a fibre of $f:\mathsf J\to\mathsf J'$ is
$\operatorname{fib}(f)^j=\mathsf J^j\oplus (\mathsf J')^{j-1}$, with differential
$(z,e)\mapsto(dz,fz-de)$. Define
\[
 T=H^2\operatorname{fib}(m),\qquad
 {\mathsf C}^\natural=\operatorname{fib}(m)[1],\qquad {\mathsf C}=\tau_{\ge1}{\mathsf C}^\natural.
\]
In degree $j$ the untruncated complex has terms
$M^{j+1}\oplus E^j$ and differential $(-dz,-mz+de)$.
The good quotient truncation replaces degree one by the quotient
by boundaries and deletes the terms below it. Thus $Z^1{\mathsf C}$, the
group of degree-one cocycles, identifies with $T$. Every $z\in M^2$
is closed, and projecting
$(z,e)$ to its cohomology class $[z]$ in degree one kills the boundaries from degree zero.
This gives a map of complexes $p:{\mathsf C}\to W[-1]$. Put
\[
 A=\operatorname{fib}(p),\qquad
 E\longrightarrow A,\quad e\longmapsto ((0,e),0),
\]
where the indicated class in ${\mathsf C}$ is taken after truncation.
On $T$ write $d$ for the map induced by $p$. Write
$[T\xrightarrow{d}W]^{1,2}$ for the complex supported in degrees
one and two in that order. The following lemma explains how this
smaller complex computes the evaluations used in the proof.
\begin{lemma}\label{lem:coeff}
The map from $E$ gives the following quotient and identifications
\begin{equation}\label{eq:ordinaryA}
 H^1 A=K_3(-)_{\Q}/(K_1(-)_{\Q}\cdot K_2(-)_{\Q}),\qquad
 H^j A=K_{4-j}(-)_{\Q}\quad(2\le j\le4).
\end{equation}
All other cohomology vanishes. There is a natural exact sequence
\begin{equation}\label{eq:ordinaryT}
 0\longrightarrow H^1A\xrightarrow{\iota}T\xrightarrow{d}
 W\xrightarrow{\cup}K_2(-)_{\Q}
\end{equation}
and a cochain map
$\Phi:[T\xrightarrow{d}W]^{1,2}\to A$ inducing the identity on the
kernel in degree one and cup product in degree two.
\end{lemma}
\begin{proof}
The long exact sequence of $\operatorname{fib}(m)$ gives
\eqref{eq:ordinaryT} with $\operatorname{coker} H^1m$ in the first
nonzero position. To identify $A$, first take the fibre of
${\mathsf C}^\natural\to W[-1]$. Before truncation this fibre contains $E$
as a subcomplex with quotient
$\operatorname{fib}(M[1]\to W[-1])$. Since $M^{>2}=0$, that
quotient is quasi-isomorphic to $(\tau_{\le1}M)[1]$. Its connecting
map to $E[1]$ is induced up to sign by $m$ on the truncation,
as is seen on $(z,0)$. The shifted truncation has no positive
cohomology and its $H^0$ is $H^1M$. The exact sequence therefore
quotients $H^1E$ by the image of $H^1m$ and leaves $H^jE$
unchanged for $j\ge2$.
Replacing ${\mathsf C}^\natural$ by ${\mathsf C}$ leaves these cohomology groups of the
fibre unchanged by its long exact sequence. The new fibre has no
terms below degree one. Now use Lemma~\ref{lem:obar}.

For $\Phi$ include $T=Z^1{\mathsf C}$ in $A^1$ and send $w$ to $(0,w)$ in
$A^2$. The differential on a cycle $t$ of ${\mathsf C}^1$ is $(0,p(t))$ in
$A$. If $w=[z]$, then
\[
 d_A((z,0),0)=((0,-mz),w).
\]
Consequently the class of $(0,w)$ corresponds to $[mz]$, with
coefficient one. The inclusion $\iota$ sends the class of a closed
$e\in E^1$ to $[(0,e)]\in T$. This also checks the assertion on
the kernel.
\end{proof}

For a field $F$, Matsumoto's theorem \cite[III, Thm.~6.1]{We} gives $H^1A(F)=\Kind(F)_{\Q}$,
since $K_2(F)$ is generated by products of units. For a tower over
$\operatorname{Spec}\Z$, Lemma~\ref{lem:ore} gives $H^1A=0$.
This distinction allows us to specify a lift uniquely on an
integral parameter scheme and then specialize it to a field where a
boundary alone need not determine a lift.

\subsection{The universal primitive}

The Steinberg relation gives the prescribed boundary for one
symbol. We need a choice of preimage compatible with inversion and
complementation over every field. Put $\mathcal U=\operatorname{Spec}\Z[u,u^{-1},(1-u)^{-1}]$. Its rational $K_2$
vanishes by Lemma~\ref{lem:ore}, since $K_1(\Z)$ and $K_2(\Z)$ are
finite, and $H^1A(\mathcal U)=0$. Hence there is a unique $b(u)\in T(\mathcal U)$ with
$d b(u)=u\wedge(1-u)$. Pull it back to obtain $b(a)$ whenever $a,1-a$
are units. In particular
\begin{equation}\label{eq:ordinaryinv}
 b(a)+b(a^{-1})=b(a)+b(1-a)=0 .
\end{equation}
Indeed, in rational unit classes $[-1]_1=0$. Put $v=[u]_1$ and
$v'=[1-u]_1$. The two transformed boundaries are
\[
 (-v)\wedge(v'-v)=-v\wedge v',
 \qquad v'\wedge v=-v\wedge v'.
\]
The sums thus have zero boundary already on $\mathcal U$, where the source
of $\iota$ is zero. Specialization gives the displayed identities.

\begin{remark}[Dependence on the product representative]
Suppose $m':M\to E$ is a second product with
$m'-m=dH+Hd$ for a homotopy $H:M^j\to E^{j-1}$. Then
$(z,e)\mapsto(z,e+Hz)$ is an isomorphism of the two fibre complexes.
For two symmetric representatives on the same model one obtains such
an $H$ by averaging a presheaf homotopy before passing to coinvariants.
This comparison acts identically on both the quotient of $K_3$
and the boundary image in \eqref{eq:ordinaryT}. Over $\mathcal U$ it must
take $b(u)$ to the corresponding primitive by uniqueness. Pullback
then proves the same assertion for every $b(a)$, even when
$H^1A(F)$ is large. This reasoning would fail if one chose unrelated
primitives over the individual fields.
\end{remark}

The primitive now varies functorially with the parameter. To use it
on ordered frames we must also fix the sign for evaluating a
coefficient cocycle on an ordinary cycle.

\subsection{Evaluation convention}\label{sec:oeval}
Two simplicial degrees enter the proof. Degree two measures the
scalar and degree three identifies the Bloch map. We keep the same
evaluation convention in both.

Let ${\mathsf J}$ be a complex of rational presheaves. For a semisimplicial
scheme $Y_\bullet$ in $\mathcal C$, put
$L_Y^{-p}=\Q[h_{Y_p}]$ with alternating face boundary and write
$C(Y_\bullet,{\mathsf J})=\operatorname{RHom}(L_Y,{\mathsf J})$ in rational presheaves.
The bounded-above complex $L_Y$ has projective terms, so ordinary Hom
computes this derived Hom. At an object $X$, $L_Y$ is the rational chain complex of the
semisimplicial set of $X$-points, written in nonpositive degrees. An $n$-cycle $z=\sum_i n_i y_i$ on
$Y_\bullet(F)$ gives a map $\Q[h_{\operatorname{Spec}F}][n]\to L_Y$,
and boundaries give nullhomotopies. Precomposition therefore defines
\[
 H^r C(Y_\bullet,{\mathsf J})\longrightarrow
 \operatorname{Hom}_{\Q}(H_n(Y_\bullet(F),\Q), H^{r-n}{\mathsf J}(F)).
\]
We denote the resulting evaluation by $\langle\ ,\ \rangle$.
It is natural in the coefficient complex.
For the total differential $\delta+(-1)^p d_{\mathsf J}$ in bidegree $(p,q)$,
where $\delta$ is the alternating face pullback, identify a component
$f_p$ of total degree $r$ with $(-1)^{rp+p(p-1)/2}f_p$ in the Hom
complex. Substitution in $d_{\mathsf J} f-(-1)^r f\partial$ gives the claimed
convention. In particular if $(h,b)$ in bidegrees $(2,2),(3,1)$ is a
cocycle for $[T\to W]^{1,2}$, its image $\beta$ under $\Phi$ satisfies
\begin{equation}\label{eq:ordinaryeval}
 \iota_F\langle\beta,z\rangle=-\sum_i n_i y_i^*b
 \quad (z\text{ a three-cycle}).
\end{equation}
Indeed $db=\delta h$, so $d\sum_i n_i y_i^*b=0$ by summing
$h$ over the faces of $\partial z=0$. The sum belongs to
$\operatorname{im}\iota_F$. Its sign in the Hom complex for
$(r,p)=(4,3)$ is negative.
For an explicit check put $s(r,p)=(-1)^{rp+p(p-1)/2}$. Matching the
internal and face differentials respectively amounts to
\[
 (-1)^p s(r+1,p)=s(r,p),\qquad
 s(r+1,p)=(-1)^{r+1}s(r,p-1)\quad(p\ge1).
\]
Both identities follow by subtracting the exponents. At $(4,2)$
the exponent is $9$, and at $(4,3)$ it is $15$.

This fixes the evaluation of a sum of primitives in $T(F)$. What
remains is to identify that sum with the particular relative class
used to define $\psi_{F,\rm tf}$, including the correction imposed
by inversion.

\section{Identifying the relative symbol}\label{sec:orelative}
We compare the primitive of Section~\ref{sec:ordinary} with the
specific relative operation used in \cite[Thms.~3.4, 3.25]{D}.
The issue is that the primitive remembers an exterior boundary,
whereas the relative construction first produces a tensor boundary
and then corrects its symmetric part. We compare the two boundaries
before passing to cycles. Throughout we fix suspension, localization
and endpoint difference conventions once for the whole diagram.

\subsection{Splitting the two endpoints}
The values at $0$ and $\infty$ are coupled by the constant
classes. Splitting off the evaluation at infinity leaves a single
map whose components record the punctures. Take a base $X$ in
$\mathcal C$ and set
$\mathsf U=\mathbb P^1_X\setminus\{1\}$, $Z_0=\{0,\infty\}$.
For a finite set $S$ of sections $t=a$ with
$a,1-a$ and all pairwise differences units on $X$, remove those
sections from $\mathsf U$ to form $U_S$. We allow $S=\varnothing$. The coordinate
$w=1/(t-1)$ identifies $\mathsf U$ with the affine line. All punctured
schemes required in the argument are included in $\mathcal C$.

We use $J$ to denote either of the two shifted input and output
complexes ${\mathsf B},E$. Write $r:J(X)\to J(U_S)$ for structural pullback and
$e_0,e_\infty$ for the two evaluations. Use the complexes and maps
\[
 L_J(S)=\ker(e_\infty),\qquad
 \ell_J=e_0|_{L_J(S)},\qquad D_J(S)=\operatorname{fib}(\ell_J).
\]
Indeed $e_\infty r=e_0r=1$, so $J(U_S)=rJ(X)\oplus L_J(S)$.
Changing endpoint coordinates by $(p,q)\mapsto(q,p-q)$ turns the
restriction of $r(c)+y$ into $(c,\ell_J y)$. The fibre of the
original restriction is therefore the direct sum of $D_J(S)$
and the contractible fibre of the identity. This change of coordinates
has determinant $-1$. In particular no division by two enters the
endpoint difference. For $S=\varnothing$ homotopy invariance makes
$L_J(S)$ acyclic, and the natural map $J(X)[-1]\to D_J(\varnothing)$
is a quasi-isomorphism. In general we have
\begin{equation}\label{eq:ordinarytriangle}
 D_J(S)\longrightarrow L_J(S)\xrightarrow{\ell_J}J(X)
      \longrightarrow D_J(S)[1].
\end{equation}
It follows that $H^2D_E(S)=K_2(U_S,Z_0)_{\Q}$ and
$H^1D_{\mathsf B}(S)=K_1(U_S,Z_0)_{\Q}$. For the latter equality, $I\to R$
preserves both $K_1$ and $K_2$ on the open scheme and on each endpoint.

In the next display omit $X$ in ${\mathsf B},E$ and tensor over $\Q$.
Multiplication on the right by pullbacks from $X$ preserves the two
summands above. For $m_0$ the multiplication on ${\mathsf B}\otimes {\mathsf B}$ before
taking coinvariants we obtain
\begin{equation}\label{eq:oprod}
\begin{array}{ccccc}
 D_{\mathsf B}(S)\otimes {\mathsf B}&\longrightarrow&L_{\mathsf B}(S)\otimes {\mathsf B}&
 \xrightarrow{\ell_{\mathsf B}\otimes1}&{\mathsf B}\otimes {\mathsf B}\\
 \downarrow\mu_D&&\downarrow\mu_L&&\downarrow m_0\\
 D_E(S)&\longrightarrow&L_E(S)&\xrightarrow{\ell_E}&E .
\end{array}
\end{equation}
Strict naturality at the endpoints gives the equality of chain maps
$\ell_E\mu_L=m_0(\ell_{\mathsf B}\otimes1)$. The left map is the induced
fibre map for this very equality. All splittings commute with base
changes preserving the marked sections and with enlarging $S$.

Let $\Q[S]$ denote the free rational vector space with basis
$\mathbf e_a$ indexed by $a\in S$. We next check that the middle
vertical map captures all degree-two puncture data. The additional
degree-one assertion ensures that no ambiguity enters when we
lift these data back to a fibre.

\begin{lemma}\label{lem:osupport}
The cofiber of $\mu_L$ has zero cohomology in degrees one and two.
In the coordinates $H^1L_{\mathsf B}(S)=\Q[S]$ and
$H^2L_E(S)=\bigoplus_{a\in S}V(X)$ given by the punctures,
$H^2(\mu_L)$ sends $\mathbf e_a\otimes z$ to the $a$-component $z$
and $H^1(\ell_{\mathsf B})$ sends $\mathbf e_a$ to $[a]_1$.
\end{lemma}
\begin{proof}
Cohomology of $L_J(S)$ is cohomology on $U_S$ modulo constants.
The function
\[
 g_a=\frac{t-a}{t-1}=1+(1-a)w
\]
equals $(1-a)(w-1/(a-1))$, with $1-a$ a unit on $X$. Its values at zero and
infinity are $a$ and $1$. Thus these functions give the indicated
basis by Lemma~\ref{lem:ore}, and multiplication by $[g_a]_1$ identifies
the $a$-summand of $H^2L_E(S)$ with $K_1(X)_{\Q}$ and that of
$H^1L_E(S)$ with $K_2(X)_{\Q}$. These coordinates agree with the
localization residues up to the fixed divisor sign. Both $L_{\mathsf B}(S)$
and ${\mathsf B}$ have cohomology only in degrees at most one. By K\"unneth the
degree-two map is an isomorphism and the degree-one map is already
surjective on $H^1L_{\mathsf B}(S)\otimes H^0{\mathsf B}=\Q[S]\otimes K_2(X)_{\Q}$.
There is no cohomology in degree three on the source.
The long exact cofiber sequence therefore gives zero in degrees
one and two, also when $S$ is empty.
\end{proof}

Thus, after splitting the constants, the middle vertical map of
\eqref{eq:oprod} has enough control in two adjacent degrees to
recover a class in the left fibre by replacing its source with the
upper middle term and keeping its target $E$ fixed.

\subsection{The induced map on relative groups}
We now construct a map from relative $K_2$ to $T(X)$. Its two
defining features are that it kills diagram products and turns the
puncture residues into the desired exterior boundary. Its value on
the unpunctured line will also fix the coefficient on $K_3$.

\begin{lemma}\label{lem:olambda}
There are natural maps
$\lambda_{X,S}:K_2(U_S,Z_0)_{\Q}\to T(X)$ killing all relative
diagram products $K_1(U_S,Z_0)_{\Q}\cdot K_1(X)_{\Q}$. For a class $v$
with residues $z_a\in V(X)$, obtained by forgetting relativity
and taking the localization boundaries along $t=a$, they satisfy
\begin{equation}\label{eq:ores}
 d\lambda_{X,S}(v)=\epsilon_1\sum_{a\in S}a\wedge z_a.
\end{equation}
On $K_3(X)_{\Q}=H^2D_E(\varnothing)$ followed by restriction to
$S$ they are $\epsilon_2\iota_X$ after the quotient in
\eqref{eq:ordinaryA}, for fixed signs $\epsilon_1,\epsilon_2$.
\end{lemma}
\begin{proof}
At the base $X$ put
\[
 \alpha_S=\ell_{\mathsf B}\otimes1:L_{\mathsf B}(S)\otimes {\mathsf B}\to {\mathsf B}\otimes {\mathsf B},\qquad
 J_S=\operatorname{fib}(m_0\alpha_S).
\]
For a map $u:P_0\to Q_0$ our fibre has terms
$P_0^j\oplus Q_0^{j-1}$ and differential $(dx,ux-dy)$ on $(x,y)$.
In this convention $D_{\mathsf B}(S)\otimes {\mathsf B}\simeq\operatorname{fib}(\alpha_S)$
via $(y,z)\otimes b\mapsto(y\otimes b,z\otimes b)$. The shift
occurs in the first tensor factor. Use the following maps
\[
 \begin{array}{rll}
 f:J_S\to D_E(S),&&(z,e)\mapsto (\mu_Lz,e),\\
 g:J_S\to\operatorname{fib}(m_0),&&(z,e)\mapsto (\alpha_S z,e),\\
 i:\operatorname{fib}(\alpha_S)\to J_S,&&(z,b)\mapsto(z,m_0 b).
 \end{array}
\]
They commute with differentials by the strict square in
\eqref{eq:oprod}. The cofiber of $f$ is quasi-isomorphic to the
cofiber of $\mu_L$ since $f$ acts identically on the subcomplex
$E[-1]$. Hence $H^2(f)$ is an isomorphism by
Lemma~\ref{lem:osupport}. We have $fi=\mu_D$ and the degree
$-1$ map $H(z,b)=(b,0)$ satisfies
\[
 (dH+Hd)(z,b)=(db,m_0 b)+(\alpha_S z-db,0)=gi(z,b).
\]
In particular $H^2(g)H^2(f)^{-1}$ kills the entire image of
$H^2(\mu_D)$. This homotopy is natural on the punctured pairs.
The inverse used here is an inverse of homomorphisms on cohomology,
so it too is natural.

For $\xi\in H^1D_{\mathsf B}(S)$ and $b\in H^1{\mathsf B}$ their diagram
product is precisely $H^2(\mu_D)(\xi\otimes b)$ by the splitting.
Thus the vanishing just proved applies to every product in the lemma.

Postcompose with $H^2$ of
$\operatorname{fib}(m_0)\to\operatorname{fib}(m)$ induced by the
coinvariant map on the first coordinate and the identity on the
second. This defines $\lambda_{X,S}$ with values in
$H^2\operatorname{fib}(m)=T(X)$. On degree two the resulting map
on residues is $H^2(\alpha_S)$ followed by the exterior quotient. Indeed the summand of the absolute puncture data at $a$
with coefficient $z_a$ has puncture coordinate
$\pm\mathbf e_a\otimes z_a$ by Lemma~\ref{lem:osupport}.
Its image is $\pm a\wedge z_a$. Summing gives \eqref{eq:ores},
without requiring an individual summand to have a relative lift.
On the subcomplex $E[-1]$ every comparison
preserves the second coordinate. Thus the class of $(0,e)$ in
$T(X)$ is exactly $\iota_X$ of the image of $[e]$ under the
quotient in \eqref{eq:ordinaryA}. The assertion for the unpunctured
pair follows by naturality from $S=\varnothing$. All signs come
from endpoint, suspension or divisor conventions. In particular
permuting the list of punctures only permutes the summands and
cannot change either sign.
\end{proof}

The construction of $\lambda$ takes place before the relative product
quotient. It descends through the diagram products by the homotopy
above. To use it on the prescribed relative map we must still account
for the products in the original definition.

\subsection{Passage through the inversion quotient}
\label{sec:prod}
There are two successive quotients to consider. The first removes
products with constants and the second imposes inversion. The first
step can be justified either by comparing the products in the
filtered colimit or by showing directly that their images under
$\lambda$ vanish. We give both arguments to distinguish the
descent needed here from the stronger assertion in
Appendix~\ref{sec:fixed}.

\noindent\textit{Comparison by a Laurent variable.}
For each fixed $S$ over a field let $\Pi$ denote the relative cup product
used in \cite[proof of Thm.~4.1, diagram after (4.3)]{BDG}, and $\Pi'$
the pairing from \eqref{eq:oprod}, both with the relative factor first.
We claim that their values on a relative $K_1$ class and a constant
unit agree in the filtered colimit of the relative $K_2$ groups.

In both descriptions the underlying relative group is that of the
homotopy fibre of restriction. In the mapping-cone description,
mapping out of the cone converts it to this fibre. The comparison
is natural on the marked pairs. Both products are biadditive and
commute with pullback, including evaluation of a Laurent variable.
For $\Pi$ use the mapping-cone pairing of
\cite[pp.~200--202, (3)--(6)]{deJeuPairs}, pulled back along the graph
of the structure map. All components of the pointed cone are regular
noetherian and finite dimensional. Lemma~2.1 there supplies
$K$-coherence. The paragraph immediately following it identifies the
groups using the homotopy limit of Quillen spaces. On the cone this
is the homotopy fibre of the restriction arrow, since mapping out
of its homotopy pushout gives the corresponding homotopy pullback.
This compares the underlying groups on the diagram before comparing
the products. For $\Pi'$ use the diagram
above. On forgetting relativity they agree on the inputs considered
here. Indeed the absolute $K_1$ groups are given by units by
Lemma~\ref{lem:ore}, also over a Laurent base, and the tensor
pairing on free modules induces the Loday product \cite{Lod}
\cite[IV, Cor.~4.6.1]{We}.

For the next two arguments write $F$ for the field and use $\varpi$
as an independent Laurent variable. Fix $\xi\in K_1(U_S,Z_0)_\Q$ and extend the marked pair by constants
to $A_0=F[\varpi,\varpi^{-1}]$. For $R_0=F,A_0$ let $\partial^{\rm end}_{R_0}$ be the
connecting map from the two copies of $K_3(R_0)_\Q$ to relative $K_2$.
The difference
\[
 \Pi(\xi_{A_0},[\varpi]_1)-\Pi'(\xi_{A_0},[\varpi]_1)=\partial^{\rm end}_{A_0}(c_0,c_\infty)
\]
has this form by exactness, since its absolute image vanishes.
The fundamental theorem for regular rings
\cite[V, Thm.~6.3 and Cor.~6.3.1]{We} gives
$c_i=b_i+[\varpi]_1\cup h_i$ with $b_i\in K_3(F)_\Q$ and
$h_i\in K_2(F)_\Q$. Evaluation at $1$ yields
$\partial^{\rm end}_F(b_0,b_\infty)=0$. Consequently for $z\in F^\times$,
\[
 \Pi(\xi,[z]_1)-\Pi'(\xi,[z]_1)
 =\partial^{\rm end}_F([z]_1\cup h_0,[z]_1\cup h_\infty).
\]
For $z=1$ the equality of the products is immediate. Otherwise
pass to $S\cup\{z\}$. The absolute class
\[
 [g_z]_1\cup(h_0-h_\infty)+[z]_1\cup h_\infty,
       \qquad g_z=(t-z)/(t-1),
\]
with base classes pulled back, has precisely the two displayed
endpoint values, since $g_z(0)=z$ and $g_z(\infty)=1$.
Exactness kills the difference at that stage. Each relative class
in the colimit has a finite representative and unit classes span
$V(F)$, proving the claim. This argument alone allows one new puncture. The proof at the
original finite stage in Appendix~\ref{sec:fixed} instead lifts
the multiplicative relations among the punctures.

\smallskip\noindent\textit{Direct vanishing at a fixed stage.}
Here is another route to the descent required below. It avoids any
comparison of the two relative products. Put
$\mathcal D(X)=H^1A(X)=K_3(X)_\Q/(K_1(X)_\Q\cdot K_2(X)_\Q)$.
For $A_0=F[\varpi,\varpi^{-1}]$, the inclusion $\mathcal D(F)\to\mathcal D(A_0)$ is an
isomorphism. Indeed the new summand $[\varpi]_1\cup K_2(F)_\Q$ is
decomposable, and evaluation at $1$ splits the inclusion.
Thus evaluation at $1$ detects every element of
$\ker(d:T(A_0)\to W(A_0))=\iota_{A_0}\mathcal D(A_0)$.

Fix a relative class $\xi$ as above. Its absolute image is
$\sum m_a[g_a]_1$ by the puncture splitting and evaluation at infinity.
Evaluation at zero gives $\sum m_a[a]_1=0$ in $V(F)$. Set
$c=\lambda_{A_0,S}\Pi(\xi_{A_0},[\varpi]_1)$. Forgetting relativity gives
the ordinary product, so its puncture coefficients are $m_a[\varpi]_1$
up to a common orientation. Consequently
\[
 dc=\pm\Big(\sum_a m_a[a]_1\Big)\wedge[\varpi]_1=0 .
\]
At $\varpi=1$ the class $c$ vanishes by biadditivity. The preceding
detection argument gives $c=0$. Evaluating at $\varpi=z$ shows
\begin{equation}\label{eq:fixedkill}
         \lambda_{F,S}\Pi(\xi,[z]_1)=0
               \qquad\text{for every finite }S.
\end{equation}
This proof uses the natural map $\lambda$ and its residue formula
from Lemma~\ref{lem:olambda}. It does not use a choice of relative
lift of a given function, nor any claim of injectivity for relative
$K_1$ at this stage.

\smallskip\noindent\textit{Comparison on cycles.}
We may now identify the values of the distinguished symbols. Passing
to cycles requires one more calculation because a sum whose exterior
boundary vanishes may have a nonzero symmetric tensor boundary.
The inversion relations supply exactly the correction.

\begin{proposition}\label{prop:ordinaryBDG}
For an infinite field $F$ and a rational exterior cycle
$z=\sum_a n_a[a]$, meaning $\sum_a n_a\,a\wedge(1-a)=0$ in $W(F)$, one has
\[
 \sum_a n_a b(a)=\epsilon_{\rm rel}\,
 \iota_F(\psi_{F,\rm tf}q_F)_{\Q}(z)\quad\text{in }T(F),
\]
with one sign independent of $F$. Here symbols on the right represent
their rational ordinary Bloch class.
\end{proposition}
\begin{proof}
Let $v_u$ denote the restriction to $\mathcal U$ of the relative class of
\cite[proof of Thm.~4.1, after (4.2)]{BDG} originally defined over
$\Z[u,u^{-1}]$. Its residue at $t=u$ is $(1-u)^{-1}$.
This residue is unchanged by restriction to $\mathcal U$, an open base
change. Equation~\eqref{eq:ores} and $H^1A(\mathcal U)=0$ give
\[
 \lambda_{\mathcal U,\{u\}}(v_u)=-\epsilon_1 b(u).
\]
Pullback to $u=a$ and then enlargement of $S$ prove this formula
simultaneously for every distinguished symbol with $a\ne0,1$.
The use of $\mathcal U$ permits specialization to all characteristics.
Only the open base change is used to transport the residue formula.
For a possibly nonflat field point, first establish the equality in
$T(\mathcal U)$ and then apply its pullback. This uses naturality of the
comparison of fibres and the specialization of the distinguished
class in \cite[proof of Thm.~4.1]{BDG}. It requires no general
base-change assertion for localization boundaries.

Any rational exterior cycle can be multiplied by a common denominator
to make its coefficients integral, and then by an integer killing its
torsion boundary in Suslin's target. This works because the latter
target rationalizes to $W(F)$. Thus the right side of the proposition
uses the rationalization of the prescribed integral map.

To identify the result on cycles one must also account for the two
quotients in the relative construction. Over $F$ take the filtered
colimit over all finite sets $S\subset F\setminus\{0,1\}$ and put
\[
 C_F=\left(\varinjlim_S K_2(U_S,Z_0)_{\Q}\right)\Big/
 \operatorname{im}\left(
 (\varinjlim_S K_1(U_S,Z_0)_{\Q})\otimes_{\Q}V(F)\right).
\]
The image uses the product $\Pi$ of \cite[before (4.4)]{BDG}.
The Laurent comparison and Lemma~\ref{lem:olambda} therefore supply
$\overline\lambda:C_F\to T(F)$. Alternatively, \eqref{eq:fixedkill}
alone gives this descent for the original pairing.
Indeed the filtered colimit of the relative $K_1$ here has the
endpoint description used in \cite[(4.3)]{BDG}. In the long exact
sequence of the pair the endpoint map on $K_2$ is onto after taking
this colimit. Constants give the diagonal, and $[g_a]_1\cup z$ has
endpoint difference $a\cup z$. These generate by Matsumoto.
Consequently relative $K_1$ in the rational colimit identifies
with the space of units having value one at both endpoints, tensored
with $\Q$. Indeed the absolute $K_1$ of each punctured line is given
rationally by units according to Lemma~\ref{lem:ore}, and rationalization
preserves kernels. This checks the precise product subgroup
at the colimit, without requiring the same surjectivity for fixed $S$.
After rationalization the exact sequence of \cite[proof of Thm.~4.1]{BDG} is
\[
 0\longrightarrow K_3^{\rm ind}(F)_{\Q}
 \xrightarrow{j} C_F\xrightarrow{\partial} V(F)\otimes_{\Q}V(F)
 \longrightarrow K_2(F)_{\Q}\longrightarrow0 .
\]
The image of the integral Tor term vanishes rationally.
Here $j$ comes from the unpunctured pair. To see the kernel at the
left directly, put $\mathcal L_F=\Q[F^\times\setminus\{1\}]$
and let $\alpha:\mathcal L_F\to V(F)$ send $\mathbf e_a$ to $[a]_1$.
By the two endpoint evaluations the divisor of a relative unit
identifies the space of these units with $\ker\alpha$. In the
coordinates given by $g_a$ the residue of its product with $b\in V(F)$
is given up to one sign by
\[
 \Big(\sum m_a\mathbf e_a\Big)\otimes b\longmapsto
 \sum_a \mathbf e_a\otimes m_a b
 \quad\text{in }\mathcal L_F\otimes V(F).
\]
The map from $\ker(\alpha)\otimes V(F)$ is injective over $\Q$. In particular no nonzero class with zero residues is
lost on factoring by products. Before this quotient the localization
map from the punctures into $K_3(F)_{\Q}$ has image the span of
$[a]_1\cdot K_2(F)_{\Q}$ by \cite[proof of Thm.~4.1, following (4.3)]{BDG}.
That span is precisely the decomposable part by Matsumoto's theorem.
These are the two steps that identify the left-hand term and the
specified inclusion $j$.

We use the tensor order in the formula for $d'_2$ in
\cite[proof of Thm.~4.1]{BDG}, so $\partial v=\sum_a z_a\otimes a$
for residues $(z_a)$. Let $\operatorname{alt}:V(F)\otimes V(F)\to W(F)$ denote the
exterior quotient $a\otimes b\mapsto a\wedge b$. The reversal of
the tensor factors relative to \eqref{eq:ores} gives
\[
 \overline\lambda j=\epsilon_2\iota_F,\qquad
 d\overline\lambda=-\epsilon_1 \operatorname{alt}\partial.
\]

Write $v_a$ for the image in $C_F$ of the distinguished symbol and
let $N$ be the span of $v_a+v_{a^{-1}}$ for $a\ne0,1$.
Put $v'=[a]_1$ and $w'=[1-a]_1$. The identities
$[a^{-1}]_1=-v'$ and $[1-a^{-1}]_1=w'-v'$ use $[-1]_1=0$.
In the prescribed tensor order this gives
\[
 \partial(v_a+v_{a^{-1}})
 =-w'\otimes v'+(v'-w')\otimes(-v')=-v'\otimes v'.
\]
Thus $\partial N=\ker\operatorname{alt}$ by polarization.
The omitted inversion sum at $1$ is zero rationally by the torsion
assertion after \cite[(4.5)]{BDG}. Also $\overline\lambda N=0$
by \eqref{eq:ordinaryinv}. Put $v=\sum_a n_a v_a$. Then
$\operatorname{alt}\partial v=-\sum_a n_a(1-a)\wedge a=0$. Choose
$\eta_{\rm inv}\in N$ with $\partial\eta_{\rm inv}=\partial v$, possible since $z$
is an exterior cycle. Then $v-\eta_{\rm inv}\in\operatorname{im}j$.
Both $v$ and $\eta_{\rm inv}$ belong to the span of the distinguished symbols.
Thus the correction stays in the subgroup on which the original
construction is made. In the construction of \cite[(4.4)--(4.5)]{BDG} the class
is taken modulo inversion sums and then lifted to the kernel of
the tensor boundary on the distinguished subgroup. The element
$v-\eta_{\rm inv}$ is such a lift, and its image modulo inversion sums is
that of $v$. Since $q_F$ keeps the symbol names, the definition in
\cite[Thm.~3.25]{D} gives $j^{-1}(v-\eta_{\rm inv})=(\psi_{F,\rm tf}q_F)_\Q(z)$
up to the universal sign.
If $\epsilon_{\rm lift}\in\{1,-1\}$ denotes this last choice of sign, we have
\[
 -\epsilon_1\sum_a n_a b(a)
 =\overline\lambda(v-\eta_{\rm inv})
 =\epsilon_2\epsilon_{\rm lift}\,\iota_F(\psi_{F,\rm tf}q_F)_\Q(z).
\]
This gives the claimed identity with
$\epsilon_{\rm rel}=-\epsilon_1\epsilon_2\epsilon_{\rm lift}$, independent of $F$.
In fact $N\cap\operatorname{im}j=0$ already follows from
$\overline\lambda N=0$ and the injectivity of $\overline\lambda j$.
Hence $\partial|_N:N\to\ker\operatorname{alt}$ is an isomorphism. The correction
$\eta_{\rm inv}=(\partial|_N)^{-1}\partial v$ is unique and functorial.
Explicitly, putting $n(a)=v_a+v_{a^{-1}}$ and $n(1)=0$, one has
\[
 (\partial|_N)^{-1}(a\otimes b+b\otimes a)
        =n(a)+n(b)-n(ab).
\]
Here $a,b$ on the left denote unit classes. The boundary calculation
proves the formula, and injectivity proves independence of the chosen
polarization. This argument also handles torsion units after tensoring
with $\Q$.
\end{proof}

The correction also describes what survives on the full relative
group, before one knows whether distinguished symbols generate it.

\begin{corollary}[The full relative quotient]\label{cor:ext}
For an infinite field $F$ put
$R_F=\ker(W(F)\xrightarrow{\cup}K_2(F)_{\Q})$.
The map induced by
$\overline\lambda$ is an isomorphism
\[
 C_F/N\xrightarrow{\ \sim\ }T(F).
\]
\end{corollary}
\begin{proof}
The image of $\operatorname{alt}\partial$ on $C_F$ equals $R_F$. In fact any lift
of an element of $R_F$ to $V(F)\otimes V(F)$ has zero cup product,
so has a preimage by the sequence in the preceding proof.
Since $\partial N=\ker\operatorname{alt}$, subtracting a member of $N$ reduces
any class in the kernel to the image of $j$. That image meets $N$
trivially. Thus both groups are extensions of $R_F$ by
$\Kind(F)_{\Q}$. On these two ends the induced maps are multiplication
by $-\epsilon_1$ and $\epsilon_2$, respectively. Exactness gives
the claim. This argument concerns the entire relative group after
the two quotients. Generation of it by distinguished symbols will
follow in Corollary~\ref{cor:present}.
\end{proof}

The comparison on cycles is now available for Theorem~\ref{ma}.
We conclude the section by checking the product descent directly
on generators, which also explains where the infinitude of the
field enters the moving argument.

\subsection{A separate check on the original products}
This argument uses naturality of $\lambda$, the residue formula and the
pullback and forgetful properties of the original pairing on pairs. It works independently of both Laurent
arguments in Section~\ref{sec:prod}.

For an infinite field $F$ put $\mathbf e_1=0$ in $\mathcal L_F$.
Via divisors, the relative units in the colimit, tensored with $\Q$,
are the kernel of $\Q[F^\times\setminus\{1\}]\to V(F)$. By the
presentation of the abelian group $F^\times$ this kernel is spanned by
\[
 r(a,b)=\mathbf e_a+\mathbf e_b-\mathbf e_{ab}.
\]
Indeed imposing these relations makes $a\mapsto\mathbf e_a$ a homomorphism
and yields an inverse from $V(F)$ to the quotient. It suffices to take
$a\ne\pm1$ and $b\notin\{1,a,a^{-1}\}$. For $a,b\ne1$ write
\[
 r(a,b)=r(a,t)+r(at,b)-r(ab,t).
\]
Omit the last term if $ab=1$. Choose $t\in F^\times$ so no remaining
pair has an entry $1$, equal entries, mutually inverse entries or both
entries in $\{\pm1\}$. Each condition excludes only finitely many $t$.
Order each pair so its first entry differs from $\pm1$.

Over the prime field take a variable $x$ avoiding $0,1,-1$, then $y$
avoiding $0,1,x,x^{-1}$, then $Z\in\mathbb G_m$. In characteristic two
remove the repeated point just once. The resulting parameter scheme
$X$ belongs to our category and $H^1 A(X)=0$ by
Lemma~\ref{lem:ore} and the vanishing of rational $K_3$ over the
prime field. On the line punctured at the disjoint sections $x,y,xy$
the unit $g_xg_y/g_{xy}$ takes value $xy/(xy)=1$ at zero and
value $1$ at infinity. As an
automorphism of the trivial line with these identity restrictions, it
defines a relative $K_1$ class. Form its relative product with $Z$ in
the original pairing. Forgetting the endpoint trivializations gives
the usual absolute product, so its residues are $Z,Z,-Z$ in additive
notation up to one sign. The boundary of its $\lambda$-image is
therefore zero by $[x]_1+[y]_1=[xy]_1$ in $V(X)$. Since $H^1A(X)=0$ the
image itself is zero. Specialize to $(a,b,z)$ for any allowed pair and
$z\in F^\times$, and pass to the colimit. There the relative unit is
uniquely specified by its underlying function. This proves vanishing on
all the original products used in the definition of $C_F$.

We have identified the primitive on Bloch cycles with the specified
relative map. To compare it with the stable representation, we now
place both classes on a single space of ordered frames over
$\operatorname{Spec}\Z$.

\section{A reduced line on a space of frames}\label{sec:frame}
Proposition~\ref{prop:ordinaryBDG} identifies the value of the
relative map on every Bloch cycle. To compare these values across
fields, we need a single space on which the symbols and the standard
representation can both be evaluated. Ordered frames provide such a
space. Their first columns determine projective points, while their
determinants supply the units that enter the coefficient complex.
We will show that after removal of rank there is just one cohomology
class up to scale in the degree relevant to the comparison.

\subsection{The semisimplicial scheme}
The use of frames keeps the group action free. The condition on
their first columns makes each cross-ratio a morphism to the open
$\mathcal U$ of Section~\ref{sec:ordinary}.

Work over $\operatorname{Spec}\Z$ and put $G=\mathrm{SL}_{2,\Z}$.
For $p\ge0$ call a tuple of frames $g_0,\ldots,g_p\in G$ generic
when their first columns $v_i$ satisfy
$\Delta_{ij}=\det(v_i,v_j)\in\mathcal O^\times$ for every $i<j$,
where the condition is imposed over the test scheme.
Let $Y_p$ be the quotient of this open of $G^{p+1}$ by simultaneous
left multiplication. It is represented by tuples with $g_0=1$, using
$g_0^{-1}$ to normalize. Omitting frames and renormalizing gives a
semisimplicial scheme $Y_\bullet$. Indeed, the face maps obey
the simplicial identities before taking the quotient, whereas
repetition of a frame would leave the open.

We have $Y_0=\operatorname{Spec}\Z$. For $p\ge1$ the normalized
columns start with $v_0=(1,0)^t$ and $v_1=(a,d_0)^t$. They form
a basis because $d_0=\Delta_{01}$ is invertible. For $i\ge2$ write
$v_i=\lambda_i(r_i v_0+v_1)$. In fact $\lambda_i=\Delta_{0i}/d_0$ is a unit
and $r_i=-\Delta_{1i}/\Delta_{0i}$. The determinants are
\[
 \Delta_{01}=d_0,\quad \Delta_{0i}=d_0\lambda_i,\quad
 \Delta_{1i}=-d_0\lambda_i r_i,\quad
 \Delta_{ij}=d_0\lambda_i \lambda_j(r_i-r_j)\quad(2\le i<j).
\]
Every factor in these expressions is a unit. For a first column
$(m,n)^t$ with $n$ a unit, all second columns making the determinant
one are $((m b-1)/n,b)^t$, with $b$ arbitrary.
Thus the $p$ free second-column parameters together with $a$ give
the affine coordinates. The $p$ torus coordinates are $d_0$ and the
$\lambda_i$ for $2\le i\le p$. This yields
\[
 Y_p\simeq\mathbb A^{p+1}\times\mathbb G_m^p
       \times\operatorname{Conf}_{p-1}(\mathbb G_m)
\]
where $\operatorname{Conf}_{p-1}(\mathbb G_m)$ parametrizes the
ordered $r_i$ with all pairwise differences invertible, and the empty
configuration is a point over the base. Adjoining a new $r_i$ removes
zero and the earlier $r_j$ from an affine line. Those sections are
pairwise disjoint by construction. Each $Y_p$ therefore belongs to
$\mathcal C$ and satisfies $H^1A(Y_p)=0$. This vanishing is what
will turn a boundary identity in the exterior square into a cocycle
identity for the primitive.

\subsection{A cocycle from the relative primitive}
Three frames give a triangle of determinant units. On four frames
the alternating sum of the four triangles is a Steinberg boundary.
Keeping track of the primitive of this boundary will determine the
class that encodes the relative map.

Use additive notation in $V$, writing $e_{ij}=[\Delta_{ij}]_1$.
For $a,b,c$ in the same unit space put
$H(a,b,c)=a\wedge b+b\wedge c+c\wedge a$. Define
\[
 h=H(e_{01},e_{02},e_{12})\in W(Y_2),\qquad
 u=\frac{\Delta_{01}\Delta_{23}}{\Delta_{02}\Delta_{13}},\qquad
 1-u=\frac{\Delta_{03}\Delta_{12}}{\Delta_{02}\Delta_{13}}\quad\text{on }Y_3 .
\]
The last equality is the Pl\"ucker relation. In particular $u$ gives
a morphism to $\mathcal U$. For the weight-two configuration construction see
\cite[Rem.~3.26]{D}, \cite[diagram (3.8)]{Gon} and
\cite[\S3, (52)--(54)]{GK}. In the last reference the argument of
(54) is $-u/(1-u)$. Its symbol is $-[u]$ in the rational pre-Bloch
group by complementation and inversion. Here the specific choice of lift matters.
For the next calculation alone write
$(a_1,a_2,a_3,a_4,a_5,a_6)=(e_{01},e_{02},e_{03},e_{12},e_{13},e_{23})$.
Expansion in the exterior square gives
\[
\begin{split}
 \delta h &= H(a_4,a_5,a_6)-H(a_2,a_3,a_6)+H(a_1,a_3,a_5)-H(a_1,a_2,a_4)\\
 &=(a_1+a_6-a_2-a_5)\wedge(a_3+a_4-a_2-a_5)=u\wedge(1-u).
\end{split}
\]
Inside exterior products and $H$ we use units as shorthand for
their classes in $V$, so $u\wedge(1-u)=[u]_1\wedge[1-u]_1$.
The universal primitive now gives $\delta h=db(u)$. Since $d$ is
natural, $d\delta b(u)=\delta db(u)=\delta^2h=0$ on $Y_4$.
The kernel of $d$ here is $H^1A(Y_4)=0$ by \eqref{eq:ordinaryT}.
Consequently $\delta b(u)=0$. The internal differential in column
three carries the sign $(-1)^3$, so $(h,b(u))$ is a total cocycle
with coefficients in $[T\to W]^{1,2}$. Write
$\beta\in H^4 C(Y_\bullet,A)$ for the class of its image under $\Phi$.

The restriction of $\beta$ to the vertex is zero because its first
component occurs in column two. We call a cohomology class
\emph{reduced} if it has this vanishing property. The next theorem
explains why the comparison can be made by a single evaluation.

\begin{theorem}[Reduced line]\label{th:line}
Evaluation at the vertex splits off rank. We have
\[
 H^4 C(Y_\bullet,A)=H^4A(Y_0)\oplus\Q\beta,\qquad H^4A(Y_0)=\Q.
\]
The second summand is detected by the cup image of $h$.
\end{theorem}
\begin{proof}
The alternating cochains of the constant system $A(Y_0)$ have
horizontal differentials $0,1,0,1,\ldots$ starting in column zero.
The positive columns thus occur in contractible pairs. Pullback from
the base splits evaluation at the vertex, and
$H^4A(Y_0)=K_0(\Z)_\Q=\Q$ by rank. To compute the reduced part, take
the objectwise cofiber of the map from this constant system to
$A(Y_\bullet)$. The splitting just exhibited identifies its total
cohomology with the kernel of evaluation. The maps from the base
are injective on cohomology by
Lemma~\ref{lem:ore} and \eqref{eq:ordinaryA}. The reduced spectral sequence has
\[
 E_1^{p,q}=H^qA(Y_p)/H^qA(Y_0)\quad(p\ge1,\ 2\le q\le4)
\]
and is zero elsewhere. For convergence replace $A$ by its good truncation through degree four.
This is an objectwise quasi-isomorphism by Lemma~\ref{lem:coeff}.
The cofiber bicomplex then has at most five rows in degrees zero
through four before passage to cohomology. Its filtration converges
and has finite diagonals. In total degree four
the only positions are $(1,3)$ and $(2,2)$.

For the reduced spectral sequence the differential on the first page is the alternating sum of the face pullbacks. At $(1,3)$ the group is $\Q e_{01}$ with differential
$e_{12}-e_{02}+e_{01}$. The three edges on $Y_2$ are independent,
being a unimodular change from $d_0,\lambda_2,r_2$ up to signs. Their exponent vectors are
$(1,0,0),(1,1,0),(1,1,1)$. This kills the
first position. At $(2,2)$ the three cyclic wedges of those edges form
a basis by the splitting on a three-torus. Indeed $K_2(\Z)_{\Q}$
and $K_1(\Z)_{\Q}$ vanish, so also there is no source at $(1,2)$.

Complete $(1,0)^t,(0,1)^t,(1,1)^t,(1,2)^t$ over $\Q$ to four frames.
Scale the first column of frame $i$ by a variable $t_i$ and the second
by $t_i^{-1}$. On this four-torus each edge becomes $[t_i]_1+[t_j]_1$ up to
a constant in additive notation. The iterated Laurent splitting
separates the cup products $[t_i]_1\cup[t_j]_1$ for $i<j$ from
products involving constants. Project the alternating omission map
to these six two-variable terms in $K_2$, ordered $01,02,03,12,13,23$.
For the three cyclic wedges one obtains
\[
 \begin{pmatrix}
 0&0&0\\0&-2&2\\0&0&0\\-2&2&0\\2&0&-2\\0&0&0
 \end{pmatrix}.
\]
For example, writing $t_{ij}=[t_i]_1\wedge[t_j]_1$, the first
wedge on a face $ijk$ contributes $t_{ik}-t_{ij}+t_{jk}$. Its
alternating sum is $-2t_{12}+2t_{13}$. The other two columns use the
cyclic permutations of the inputs $t_i+t_j,t_i+t_k,t_j+t_k$ in
additive notation. The kernel is $\Q(1,1,1)$, so the original kernel
has dimension at most one. The sum of the cyclic wedges lies in the kernel before pullback by $db(u)=\delta h$, since
$\cup\circ d=0$. It is nonzero
on $Y_2$. Higher differentials cannot meet $(2,2)$ since column zero
and rows below two have disappeared. Indeed, for $r\ge2$ the
source of an incoming differential is $(2-r,r+1)$ and the target
of an outgoing differential is $(2+r,3-r)$. The reduced cocycle $\beta$
has precisely this leading component by Lemma~\ref{lem:coeff}.
Here the three wedges span $K_2(Y_2)_{\Q}$ before applying the
alternating omission map. The four-torus is used solely to bound
its kernel, so no injectivity of restriction on $K_2(Y_3)$ is needed.
\end{proof}

The generator is detected on triangles even though its definition
also records a primitive on tetrahedra. This suggests retaining only
the first four columns of the complex.

\subsection{A finite proof using two residues}
We give a second computation that takes place on the three-skeleton.
It isolates the exact part of the complex needed for comparison
with group homology and replaces the four-torus restriction by
two valuations. Write $\operatorname{Tot}_{0\le p\le3}$ for the
quotient total complex obtained by discarding columns $p\ge4$.

\begin{proposition}[Three-skeleton comparison]\label{prop:skel}
Let $\mathcal V_3$ be the kernel of evaluation at $Y_0$ in
$H^4\operatorname{Tot}_{0\le p\le3} A(Y_p)$. The column-two class
identifies $\mathcal V_3$ with
\[
  \ker\big(K_2(Y_2)_\Q\xrightarrow{\delta}K_2(Y_3)_\Q\big)
           =\Q\cdot\operatorname{cup}(h).
\]
Restriction from the full reduced group to $\mathcal V_3$ is an
isomorphism. The dimension computation can be made without the
four-torus test.
\end{proposition}
\begin{proof}
For a reduced cocycle subtract a coboundary to remove column zero.
The component in column one then has class in
$H^3 A(Y_1)=\Q e_{01}$. Its alternating image must vanish.
Since $e_{12}-e_{02}+e_{01}\ne0$ in $V(Y_2)$, one can also remove
column one. Column two now has a class in the displayed kernel.

To check independence of these choices, consider a coboundary
vanishing in columns zero and one. Remove the column-zero part
of its primitive by $H^3 A(Y_0)=0$, then its column-one part
by $H^2 A(Y_1)=0$. This changes the primitive by coboundaries.
Its column-two contribution to the original boundary is now vertically
exact. The resulting map is injective, since an exact column two
can be removed and $H^1 A(Y_3)=0$ handles column three.
Conversely a vertical representative in column two of a kernel
class has vertically exact alternating image. Choose a primitive
for that image in column three. These components form a cocycle
on the three-skeleton with the specified leading class.

For the dimension put $y=\lambda_2$, $z=\lambda_3$, $r=r_2$, $s=r_3$.
The six edge determinants in order $01,02,03,12,13,23$ are
\[
 d_0,\quad d_0y,\quad d_0z,\quad -d_0yr,\quad -d_0zs,\quad d_0yz(r-s).
\]
Restrict to the function field of $Y_3$. Apply the tame residue at
$y=0$ and take the orders at $d_0=0$ and at $r=0$ in the residue field.
These valuations exist on the function fields even though the edge
determinants are units on the open. With
$\partial_y\{y,u\}=[\bar u]_1$ for units, the resulting matrix on
the alternating images of the three cyclic cups is
\begin{equation}\label{eq:resminor}
 \begin{pmatrix}1&0&-1\\0&-1&1\end{pmatrix}.
\end{equation}
To compute the entries, let $v_t$ denote order at $t=0$
for $t=d_0,r$. Write each determinant as $f=y^i f_0$ with
$f_0$ a unit at $y=0$, and assign the pair $(i,v_t(\bar f_0))$. In the displayed edge order the
first coordinates are $(0,1,0,1,0,1)$. The second coordinates are
$(1,1,1,1,1,1)$ for $d_0$ and $(0,0,0,1,0,0)$ for $r$.
For a second determinant $g=y^j g_0$, then the tame residue of $\{f,g\}$
in rational units is $i[\bar g_0]_1-j[\bar f_0]_1$. Applying $v_t$
gives the determinant of the two pairs. For \eqref{eq:resminor}
take these determinants in cyclic order on each face and sum
the faces $123,023,013,012$ with signs $+,-,+,-$.
The minor in the first two columns is $-1$. This gives the upper
bound one without an injectivity assertion at the generic point.
The cup image of $h$ is nonzero and belongs to the kernel by
$\delta h=db(u)$. It is realized by the restriction of $\beta$.
For the full complex any class vanishing on the three-skeleton
has a representative starting in column four. The filtration
there has zero degree-four cohomology since $H^q A(Y_p)=0$ for
$q\le1$ and the good truncation gives finite diagonals. Thus
restriction is injective and its image contains the generator.
\end{proof}

A three-cycle in the full resolution is available on this skeleton
with the same coefficients. This suffices for evaluating a restricted
class. The third homology of a truncated resolution need not be
group homology, as the boundaries from dimension four are missing.
We return to the full complex for that identification. The line
just computed will then contain both classes whose evaluations
we need to compare.

\section{The tautological class and the same homology cycle}
\label{sec:taut}
The same tuple of frames has two interpretations. It determines a
bar simplex by comparing successive frames, and it determines a
projective configuration by taking first columns. We show that
the first construction evaluates the standard representation,
while the second evaluates Suslin's projection of that very class.
This identification is needed before any comparison of scalars can
be turned into a statement about the prescribed maps.

\subsection{The standard representation on frames}
For a cochain complex ${\mathsf J}$ let $\mathbb H({\mathsf J})$ denote its rational
Eilenberg--Mac Lane spectrum, so that
$\pi_j\mathbb H({\mathsf J})=H^{-j}{\mathsf J}$. Write $B\mathrm{GL}_2$ for the
presheaf of classifying spaces of the discrete matrix groups.
In presheaves of spaces form
\[
 |Y_\bullet|\longrightarrow B\mathrm{GL}_2
 \longrightarrow \Omega^\infty R\longrightarrow \Omega^\infty\mathbb H(A[4]).
\]
The first
arrow forgets the open condition in the homogeneous bar construction
and uses the standard representation. The second sends the trivial
bundle with its automorphisms into $K$-theory, subtracts the constant
bundle of rank two and rationalizes. The last comes from $E\to A$.
These are maps of presheaves, using extension of scalars on projectives.
There is no representability assumption on $B\mathrm{GL}_2$.
Indeed $E[4]=R$ in the rational complex model. By the adjunction
between rational chains and the underlying space of a rational
spectrum, the composite represents a morphism $L_Y\to A[4]$
in the derived category of presheaves. Denote its class by
$\gamma\in H^4 C(Y_\bullet,A)$. At the unique vertex we subtract
the rank-two trivial bundle from itself, so $\gamma$ is reduced.

Explicitly the homogeneous simplex $[g_0,\ldots,g_j]$ maps to the
bar simplex $(g_0^{-1}g_1,\ldots,g_{j-1}^{-1}g_j)$ in the convention
where internal faces multiply consecutive labels in order.
These labels are invariant under the left action. Omitting an
internal frame composes its two edges, and the end faces drop the
outer edges. Thus this is the usual comparison to the bar resolution
itself and introduces no permutation or alternating average.

For this bar convention we can use row modules with arrows
$v\mapsto vg$. Composition of two successive arrows then has label
$gg'$. In the categorical nerve of column modules the equivalent
description uses transpose labels. The convention sending a bar
label to its inverse in the column nerve gives the same map on
$\mathrm{SL}_2$. Indeed for $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
$g^t=Jg^{-1}J^{-1}$. Conjugation is a natural isomorphism of
representations. In particular the two conventions agree on the
restricted homology classes before passing to any quotient, also in
characteristic two. We fix the bar identification also for stabilization
and the Hurewicz map.

We now pass from the universal class to an infinite field $F$. The
augmented rational chain complex on generic tuples before taking the
left quotient is a free resolution of the trivial
$\mathrm{SL}_2(F)$-module. The left action is free on each tuple.
For exactness, any cycle uses only finitely many first-column lines.
Choose a new line in $\mathbb P^1(F)$, complete a nonzero vector on it
to a frame and prepend this frame to every tuple in the cycle.
The boundary of the resulting chain is the cycle, since the remaining
faces cancel by the cycle condition. This argument also works on the
augmentation kernel in degree zero. Inclusion in the homogeneous bar
resolution preserves augmentation and therefore induces an isomorphism
on homology after coinvariants. In particular,
\[
 H_3(Y_\bullet(F),\Q)=H_3(\mathrm{SL}_2(F),\Q).
\]

Write $\mathrm{SL}(F)$ and $\mathrm{GL}(F)$ for the stable groups
under adjoining an identity block, and $\mathrm{st}$ for the induced
map on homology. Denote by $h_{\rm SL}$ the Hurewicz homomorphism
on the plus construction $B\mathrm{SL}(F)^+$, with its target
identified by homology invariance under the plus construction.
The map through which we will evaluate $\gamma$ is
\[
 p_F:H_3(\mathrm{SL}_2(F),\Q)\xrightarrow{\rm st}
 H_3(\mathrm{SL}(F),\Q)\xrightarrow{h_{\rm SL}^{-1}}
 K_3(F)_{\Q}\xrightarrow{\rm quot}\Kind(F)_{\Q}.
\]
Use the plus-construction identification of homotopy groups in
degrees at least two. The integral Hurewicz sequence
\[
 K_2(F)\xrightarrow{[-1]_1\cdot}K_3(F)
 \xrightarrow{h_{\rm SL}}H_3(\mathrm{SL}(F),\Z)\longrightarrow0
\]
of \cite[p.~232, Cor.~5.2]{Su} and \cite[IV, Cor.~1.20]{We} justifies the rational inverse since the
first image is killed by two.

\begin{lemma}\label{lem:taut}
For every infinite field $F$ and every rational three-cycle $z$
of generic frames over $F$ modulo the left action,
$\langle\gamma,z\rangle=p_F([z])$.
\end{lemma}
\begin{proof}
The rank-corrected group completion sends $g$ to $(g,1)$ on
$(F^2,F^2)$, compatibly with adding the same trivial space to both
entries. The group completion of $\coprod_n B\mathrm{GL}_n(F)$
models the $K$-space since every projective is free and all exact
sequences split. The transition at each step of the telescope is induced
by $g\mapsto g\oplus1$. The group-completion map on the rank-zero component is stabilization
followed by $B\mathrm{GL}(F)\to B\mathrm{GL}(F)^+$
\cite[IV, \S4, Thm.~4.9 and its proof]{We}. Here the telescope
computes stabilized homology. The plus construction then kills the
perfect subgroup while preserving that homology. On the special linear group it lifts
to the simply connected cover $B\mathrm{SL}(F)^+$, since the stable
elementary subgroup is $\mathrm{SL}(F)$. The plus maps preserve homology.

The class used for evaluation is therefore pulled back from the
stable cover on field points. If $z$ is represented in the generic
resolution, its image in the homology of that cover is
$\mathrm{st}([z])$. The constant summand has zero effect on
positive-dimensional reduced homology.
The chain comparison from a simplex to its characteristic
singular simplex commutes with faces and has degree one on every
relative cell, hence is a quasi-isomorphism by the skeletal filtration.
For a based space $X$, let $\operatorname{hur}_X$ denote the
rational Hurewicz map in the degree under consideration.
For a based map $f:X\to\Omega^\infty\mathbb H({\mathsf J})$ with adjoint
$\widehat f$ on reduced rational chains, one has
\[
 H_3(\widehat f)(\operatorname{hur}_X x)=(\pi_3f)_\Q(x)\in H^{-3}{\mathsf J}
 \qquad (x\in\pi_3X\otimes\Q).
\]
Pull back to a representative $S^3\to X$ and use the orientation
$\widetilde C_*(S^3,\Q)\simeq\Q[3]$, then extend linearly.
For $X=B\mathrm{GL}(F)^+$, take ${\mathsf J}=A(F)[4]$ and $f$ given by
rationalization followed by the shifted map from $E$. Use
$x=h_{\rm SL}^{-1}\mathrm{st}([z])$ via the simply connected cover.
If $i:\mathrm{SL}\to\mathrm{GL}$ is inclusion, then
$\operatorname{hur}_X x=i_*\mathrm{st}([z])$ by naturality. The map on $\pi_3$ is
the quotient of \eqref{eq:ordinaryA} with coefficient one. Thus
\[
 \langle\gamma,z\rangle=H_3(\widehat f)(i_*\mathrm{st}([z]))
             =\mathrm{quot}(x)=p_F([z]).
\]
Only the stabilized class must be rationally spherical.
\end{proof}

Lemma~\ref{lem:taut} fixes the multiplicity of the standard
representation. To connect this calculation to the primitive
$b(u)$ we still have to identify the projective coordinate on
the original cycle, before stabilization.

\subsection{The projective configuration of the same cycle}
The order of the first three lines fixes the coordinate of the
fourth. Changing the order can therefore change the sign of the
final formula. We keep the order in Suslin's resolution throughout.

\begin{lemma}\label{lem:sus}
For every infinite field $F$ the map $p_F$ is onto. With Suslin's convention
$(0,\infty,1,a)\mapsto[a]$, and any rational three-cycle $z=\sum_i n_i y_i$
of generic frames modulo the left action, one has
\[
 (s_F)_{\Q}\,p_F([z])=\sum_i n_i[1-u(y_i)]
                  =-\sum_i n_i[u(y_i)]\quad\text{in } B(F)_{\Q}.
\]
\end{lemma}
\begin{proof}
The map in \cite[Lemma~5.1 and the preceding paragraph]{HT}
is exactly $p_F$ after rationalization. Indeed its intermediate
quotient is $K_3(F)/(\{-1\}\cdot K_2(F))$, and the subsequent map
kills the remaining decomposables. This proves surjectivity even
in positive characteristic. For the normalization use the following
configuration argument. In \cite[\S2, Lemma~2.2]{Su}, the homomorphism
$\theta_2$ on the third homology of $\mathrm{GL}_2(F)$ uses ordered
distinct projective points. Projection of a generic frame to its
first-column line gives an equivariant comparison from the free
resolution above to that configuration complex. The latter is
acyclic after augmentation by the new-line contraction.
Any two such comparisons are equivariantly chain homotopic by
lifting from a free resolution, even though the target need not be
free. More precisely, restrict the homogeneous $\mathrm{GL}_2$
resolution to $\mathrm{SL}_2$, include the generic resolution and
compose with Suslin's comparison to the complex of projective points.
Compare this composite with first-column projection. After a homotopy
has been constructed in smaller degrees, the remaining difference in
degree $n$ lands in the cycles of the projective complex. Acyclicity
gives a surjection onto them from degree $n+1$, and the source in
degree $n$ is free. This constructs the next homotopy before passing
to coinvariants. The coordinate of the line of a nonzero vector $x$
is determined by the fractional linear map
\[
 x\longmapsto
 \frac{\det(v_0,x)\det(v_1,v_2)}
      {\det(v_0,v_2)\det(v_1,x)}
\]
which sends the first three lines in their given order to $0,\infty,1$.
It sends the fourth to $\Delta_{03}\Delta_{12}/
(\Delta_{02}\Delta_{13})=1-u$. For the columns
$(1,0)^t,(0,1)^t,(1,1)^t,(1,a)^t$ this value is $a$.
Thus the projective value is $[1-u]$. In the notation of
\cite[Rem.~3.13]{D} the coordinate $\operatorname{cr}_3$ on the
same tuple is $(1-u)^{-1}$, since that convention uses $(a,1)^t$
for the fourth column. The quotient $q_F$ retains symbol names.
There is no second change of coordinate. Complementation is negation
in the rational pre-Bloch group \cite[Lemmas~1.3--1.5]{Su}.
Only the full sums are asserted to be cycles.
One can check the order already on the boundary of the normalized
five-tuple $(0,\infty,1,a,b)$. With $\rho=b/a$ and $w=(1-a)/(1-b)$
the five successive face coordinates are
\[
                  w,\quad \rho w,\quad \rho,\quad b,\quad a .
\]
Their alternating sum is the ordinary five-term relation, with
each coefficient of absolute value one. This checks the convention
of \cite[p.~221, Lemma~2.2]{Su}. The comparison on homology still
requires stabilization.

Write $\mathrm{GM}(F)$ for the stable monomial group, consisting of
matrices with one nonzero entry in each row and column.
Projection onto the underlying permutation splits by permutation
matrices. The commutator subgroup $M_{\rm mon}$ of
$\mathrm{GM}(F)$ consists of the matrices of
determinant one with even permutation \cite[p.~232]{Su}.
By \cite[\S4, opening paragraph, p.~227]{Su}, stabilization from
$\mathrm{GL}_3$ is an isomorphism in third homology.
The stable configuration map restricts to $\theta_2$ by
\cite[\S3, Lemma~3.4]{Su}. Suslin splits off the permutation
summand in monomial homology and divides general linear homology
by the image of the kernel of projection onto this summand \cite[Lemma~4.3, Lemma~5.4 and Prop.~5.1]{Su}.
To see which map is induced on $K_3$, use the diagram in the
proof of \cite[Lemma~5.4]{Su}. It carries a representative in
$\pi_3(B\mathrm{SL}^+)$ along the ordinary Hurewicz map, then
includes it in stable general linear homology modulo the indicated
monomial image. The same diagram with the permutation part split off
is used in \cite[Prop.~5.1]{Su}. The isomorphism from this last
quotient to $B(F)$ is induced by the stable configuration map.
Thus the induced map from $K_3$ is the stable Hurewicz map followed
by the configuration map. It kills decomposables and gives the
projection in \cite[p.~237, Thm.~5.2]{Su}. The quotient by all monomial
homology gives $B(F)/\langle2c_F\rangle$ in
\cite[Thms.~4.1 and 5.1]{Su}, which agrees rationally.
More explicitly, let $i_2:\mathrm{SL}_2\to\mathrm{GL}_2$,
$i:\mathrm{SL}\to\mathrm{GL}$ be inclusion, and write $\theta$
for the stable configuration map with rational coefficients.
Let $h_{\rm GL}$ denote the Hurewicz map on $B\mathrm{GL}(F)^+$,
identifying its third homotopy group with that of its simply connected
cover. If
$x=h_{\rm SL}^{-1}\mathrm{st}([z])$, naturality of the Hurewicz
map for the covering map gives
\[
 h_{\rm GL}(x)=i_*\mathrm{st}([z])=\mathrm{st}\,(i_2)_*[z].
\]
Consequently
\[
 (s_F)_\Q p_F([z])=\theta h_{\rm GL}(x)
    =\theta_2(i_2)_*[z]=\sum_i n_i[1-u(y_i)] .
\]
For the first equality the quotient map in
\cite[pp.~233--234, Lemma~5.4 and Prop.~5.1]{Su} is essential.
The Hurewicz map is taken on the stable special linear group. Its
image is included in stable general linear homology and then
projected. No inverse of the general linear Hurewicz map occurs.
For the second equality the restriction from rank three is exactly
\cite[pp.~226--227, Lemma~3.4]{Su}.
The finite permutation groups have zero positive rational homology,
as does their filtered union. The discarded permutation contribution
and $2c_F$ thus introduce no scalar in the rational equality.

\smallskip\noindent\textit{A check on the quotient map.}
With the perfect subgroup $M_{\rm mon}$ of
\cite[Lemma~5.4]{Su} and images understood in all quotients, the rational
factorization just used can be read from left to right as
\[
 \begin{aligned}
 K_3(F)_\Q
   &\xrightarrow{h_{\rm SL}} H_3(\mathrm{SL}(F),\Q)
   \longrightarrow H_3(\mathrm{SL}(F),\Q)/\mathrm{im}\,H_3(M_{\rm mon},\Q)\\
   &\xrightarrow{i_*}
 H_3(\mathrm{GL}(F),\Q)/\mathrm{im}\,H_3(\mathrm{GM}(F),\Q)
   \xrightarrow{\ \bar\theta\ } B(F)_\Q .
 \end{aligned}
\]
The arrow labelled $i_*$ is induced by inclusion. Its inverse
on the quotient in the proof on p.~233 is induced by adjoining
the reciprocal determinant. On special linear matrices this adds
a single identity block. Proposition~5.1 on p.~234 removes the
permutation part and the discussion immediately following it
identifies the image of the decomposables. The remaining kernel
in Theorem~5.2 is torsion. Thus the composite is precisely the
rational projection used there, with no transfer or averaging
factor. Vanishing of rational permutation homology does not imply
vanishing of monomial homology.

For a separate check, $\theta_2$ is onto $B(F)_{\Q}$ by
\cite[Thm.~2.1]{Su}. It factors through projective linear homology
because scalars act trivially on the entire configuration complex.
First project the bar resolution and then compare to that complex,
using the same uniqueness up to homotopy. The kernel of
$\mathrm{SL}_2\to\mathrm{PSL}_2$ is finite and
$\mathrm{PGL}_2(F)/\mathrm{PSL}_2(F)$, with $\mathrm{PSL}_2(F)$
meaning the image, is $F^\times/(F^\times)^2$. The latter is locally
finite even in characteristic two. Its higher rational homology with
arbitrary rational coefficients vanishes by filtered union in the bar
complex. In the homology spectral sequence for the first extension
the finite central kernel therefore contributes only in degree zero.
For the second extension only the degree-zero column survives, so
the map out of the homology of $\mathrm{PSL}_2(F)$ is the projection
to coinvariants. Composing gives a surjection from
$H_3(\mathrm{SL}_2(F),\Q)$ onto $H_3(\mathrm{PGL}_2(F),\Q)$.
Thus $\theta_2(i_2)_*$ is surjective, and the displayed comparison
with $(s_F)_{\Q}$ gives the claimed surjectivity of $p_F$ again.
\end{proof}

On three-cycles the complement in Lemma~\ref{lem:sus} contributes
a minus sign, exactly as the evaluation of $\beta$ does in
\eqref{eq:ordinaryeval}. Once we know the ratio of the two reduced
classes, these identities will determine the composite in
Theorem~\ref{ma} on the image of $p_F$, which is the whole rational
indecomposable group. We compute that ratio using two-cycles instead,
where both evaluations are products of units.

\section{Determination of the scalar in degree two}\label{sec:torus}
Theorem~\ref{th:line} places $\beta$ and $\gamma$ on the same
rational line over $\operatorname{Spec}\Z$. A functional nonzero
on $\gamma$ will therefore determine the coefficient of $\beta$
relative to $\gamma$. A pair of commuting
diagonal matrices supplies a two-cycle on which the two constructions
admit particularly simple descriptions. For $\beta$ we compare two
triangles of determinants. For $\gamma$ we compare the two characters
of the standard representation on the diagonal torus.

\subsection{Two characters and two triangles}
We first use two independent variables to compute the classes in
$K_2$ itself. A residue followed by a valuation will detect the
common absolute coefficient. We then give a one-variable test
that suffices on its own.
\begin{proposition}[Calibration on one commuting square]\label{prop:torus}
The reduced classes $\beta$ and $\gamma$ differ by a sign.
This comparison takes place over $\operatorname{Spec}\Z$.
\end{proposition}
\begin{proof}
Include $L=\Q(x,y)$ in the test category, with $x,y$ independent.
For $a\in L^\times$ put
\[
 \mathsf{d}(a)=\begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix},\qquad
 B_0=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad \kappa_a=a^{-1}-a .
\]
Write $z(x,y)$ for the following difference in
the complex of generic frames modulo simultaneous left translation. Abbreviating $z(x,y)$ to $z$, we have
\[
 z=[B_0,\mathsf{d}(x)B_0,\mathsf{d}(xy)B_0]-[B_0,\mathsf{d}(y)B_0,\mathsf{d}(xy)B_0].
\]
Indeed the edge determinants of the first triangle in order $01,02,12$
are $\kappa_x,\kappa_{xy},\kappa_y$ and those of the second are $\kappa_y,\kappa_{xy},\kappa_x$,
all nonzero. The two long edges agree and
$[\mathsf{d}(x)B_0,\mathsf{d}(xy)B_0]=[B_0,\mathsf{d}(y)B_0]$, with the analogous equality
on exchanging $x,y$. Thus $\partial z=0$.

Evaluation takes values in $H^2 A(L)=K_2(L)_{\Q}$.
The sign in bidegree
$(2,2)$ of Section~\ref{sec:oeval} is negative. Since $\Phi$ in
that degree induces cup product and reversal changes the sign of $H$,
\[
 \langle\beta,z\rangle=-2\big(\{\kappa_x,\kappa_{xy}\}
                  +\{\kappa_{xy},\kappa_y\}+\{\kappa_y,\kappa_x\}\big).
\]
An identity in the exterior square reduces the expression
in parentheses to a single symbol. Set $a=1-x^2$, $b=1-y^2$, $c=1-x^2y^2$ and
$\operatorname{Stn}(v)=v\wedge(1-v)$ for $v\ne0,1$. Then
\[
\begin{aligned}
 2H(\kappa_x,\kappa_{xy},\kappa_y)-2x\wedge y
   &=-2\operatorname{Stn}(a/c)-\operatorname{Stn}(x^2)\\
   &\quad-\operatorname{Stn}(y^2)+\operatorname{Stn}(x^2y^2).
\end{aligned}
\]
To verify this in the exterior square of the multiplicative group,
use $\kappa_x=a/x$, $\kappa_{xy}=c/(xy)$, $\kappa_y=b/y$ and $1-a/c=x^2b/c$.
Expanding both sides gives
\[
 2(a\wedge c+c\wedge b+b\wedge a
   +x\wedge a-y\wedge b+(y/x)\wedge c).
\]
All four Steinberg terms on the right vanish after cup
product by the Steinberg relation. Hence
$\langle\beta,z\rangle=-2\{x,y\}$. This is nonzero since
the residue of $\{x,y\}$ at $x=0$ is $[y]_1$ up to sign, of
valuation $\pm1$ at $y=0$.

One may also check the coefficient without the full exterior
identity. For $f\in L^\times$ put
\[
 \nu_{x,y}(f)=(v_x(f),v_y((x^{-v_x(f)}f)|_{x=0})),
\]
where $v_x$ and $v_y$ are orders at $x=0$ and $y=0$ in the
successive fields. Choose the iterated residue sign taking
$\{x,y\}$ to one. On $\{f,g\}$ this functional is
$\det(\nu_{x,y}(f),\nu_{x,y}(g))$ by the
tame symbol formula. The vectors for $\kappa_x,\kappa_{xy},\kappa_y$ are
\[
 (-1,0),\quad(-1,-1),\quad(0,-1).
\]
The cyclic determinants are $1,1,-1$.
Thus the value on $\langle\beta,z\rangle$ is $-2$.

Under the bar map the cycle $z$ becomes
$[\mathsf{d}(x)\mid \mathsf{d}(y)]-[\mathsf{d}(y)\mid \mathsf{d}(x)]$ up to simultaneous conjugation
by $B_0$. This is the image of the fundamental class of the
topological torus $T^2=B\Z\times B\Z$ by the two commuting matrices.
In fact the $(1,1)$ shuffle has these two terms with opposite signs.
We only use this map to the bar construction.
No map from the whole torus to the generic open is required.

For a space $X$ write $K_L^0(X)=[\Sigma^\infty X_+,K(L)]$ for
cohomology with coefficients in the algebraic $K$-theory spectrum of $L$.
Let $\chi_{a,b}$ denote the class of the one-dimensional representation
of $\Z^2$ with generator actions $a,b$. If $\chi_a$ denotes the
corresponding class on a circle, write $\mathrm{pr}_1,\mathrm{pr}_2$ for
the circle projections. Then
$\chi_{a,b}=\mathrm{pr}_1^*\chi_a\cdot\mathrm{pr}_2^*\chi_b$.
This follows by tensoring the two line representations and using the
compatibility of the map from the groupoid of isomorphisms with
the product on group completion
\cite[IV, Thm.~4.6 and Cor.~4.6.1]{We}. Explicitly the product
of the two one-object groupoids gives the character
$(m,n)\mapsto a^m b^n$ by tensoring line automorphisms.
Subtract the restrictions to the axes and add back the basepoint
value after group completion. Thus
\[
 \chi_{a,b}-\chi_{a,1}-\chi_{1,b}+1
   =(\chi_a-1)\boxtimes(\chi_b-1)
\]
is the pullback from $S^1\wedge S^1$ of the product
$[a]_1\cdot[b]_1\in\pi_2 K(L)$
\cite[IV, Thm.~1.10 and Example~1.10.1]{We}.
The quotient of the torus by the two coordinate circles sends its
fundamental class to a generator of $\widetilde H_2(S^2,\Z)$.
The terms pulled back from the two circles evaluate to zero because
$H_2(S^1,\Q)=0$, and the constant term vanishes for the same reason
on a point. On the sphere, evaluation is the induced map on $\pi_2$,
by the fundamental-class argument of Lemma~\ref{lem:taut} in degree
two. After rationalization the map $E\to A$ induces the
identity on $K_2(L)_{\Q}$. Consequently this computation gives
the evaluation of $\chi_{a,b}$ as $\{a,b\}$ up to the fixed sphere sign.
Changing the nerve convention inverts both generators at once and
does not change their product.

The rank-corrected diagonal representation has class
$\chi_{x,y}+\chi_{x^{-1},y^{-1}}-2$. It follows that
\[
 \langle\gamma,z\rangle=\pm\big(\{x,y\}+\{x^{-1},y^{-1}\}\big)
                  =\pm 2\{x,y\},\qquad
 \partial_x\langle\gamma,z\rangle=\pm 2[y]_1.
\]
The same linear functional therefore has nonzero values of equal
absolute coefficient on the two classes. The reduced line of
Theorem~\ref{th:line} gives $\beta=\pm\gamma$.
This comparison holds in a single group computed from
$A(Y_p)$ over $\Z$. In particular every evaluation on a three-cycle
in the same test category uses that same sign. No homomorphism
$L\to F$ is required.
\end{proof}

The two-variable computation identifies both classes in $K_2(L)_\Q$.
For the purpose of comparing them on the reduced line we can use
less information, namely a single nonzero residue coordinate.

\subsection{Detection with a single variable}\label{sec:onevar}
Here is a shorter calibration that can replace the exterior-square
calculation in Proposition~\ref{prop:torus}. It uses only the reduced
line of Theorem~\ref{th:line}, the two triangles and the bar
interpretation of the standard representation. In particular it does
not presuppose the conclusion of Proposition~\ref{prop:torus}.

\begin{proposition}[A residue coordinate]\label{prop:coordinate}
Fix a rational prime $\ell$ and take $L_0=\Q(t)$ in the test
category. Let $z_\ell$ be the two triangles of
Proposition~\ref{prop:torus} formed directly with $(x,y)=(t,\ell)$.
Choose the residue convention $\partial_t\{t,u\}=[\bar u]_1$ for a
$t$-adic unit $u$. On the reduced line the functional
\[
  \mathcal L_\ell(\alpha)=
     \operatorname{ord}_{\ell}\partial_t\langle\alpha,z_\ell\rangle
\]
is an isomorphism onto $\Q$. It satisfies
$\mathcal L_\ell(\beta)=-2$ and $\mathcal L_\ell(\gamma)=\pm2$.
\end{proposition}
\begin{proof}
All three determinants are nonzero. We construct the cycle in $L_0$
itself, so no specialization of the field $\Q(x,y)$ is involved.
Write $\nu(f)=\operatorname{ord}_t f$ and
$f_0=(t^{-\nu(f)}f)|_{t=0}$. In additive rational unit notation,
\[
 \partial_t\{f,g\}=\nu(f)[g_0]_1-\nu(g)[f_0]_1.
\]
The possible sign unit is torsion. For $f_1=\kappa_t$, $f_2=\kappa_{\ell t}$,
$f_3=\kappa_\ell$ the pairs $(\nu(f),f_0)$ are
$(-1,1)$, $(-1,\ell^{-1})$ and $(0,f_3)$, respectively. Thus
\[
 \partial_t\big(\{f_1,f_2\}+\{f_2,f_3\}+\{f_3,f_1\}\big)
       =[\ell]_1-[f_3]_1+[f_3]_1=[\ell]_1.
\]
Reversal of the short edges gives a factor of two, and
Section~\ref{sec:oeval} supplies the minus sign. This proves the
first value. The two characters of the diagonal representation
contribute $\{t,\ell\}$ and $\{t^{-1},\ell^{-1}\}$ with the same
orientation, as in the circle calculation above. Both residues
equal $[\ell]_1$, giving the other value. The source has dimension
one and the first value is nonzero.
\end{proof}

\smallskip\noindent\textit{Independent normalization by two stable symbols.}
The following calculation of $\mathcal L_\ell(\gamma)$ uses neither
the product of line characters nor the big-cell word of Appendix~\ref{sec:Steinberg-defect}.
Write $x=t$, $y=\ell$, $g=\mathsf{d}(x)$ and $g'=\mathsf{d}(y)$, stabilized by an
identity entry. The bar image is $[g\mid g']-[g'\mid g]$ up to
simultaneous conjugation. Since the stable elementary group is
perfect, the map to its plus construction identifies $H_2$ with
$\pi_2$ by Hurewicz. In the central extension model of
\cite[IV, Prop.~1.7 and Cor.~1.7.1]{We} this identification sends
the bar difference to the commutator of two lifts up to orientation.
Indeed lift the edges by a section $s$. The two triangle defects
$s(g)s(g')s(gg')^{-1}$ and $s(g')s(g)s(g'g)^{-1}$ have the same
last edge. Taking the quotient leaves precisely the commutator.
This computes the boundary identification directly. A lifted boundary loop reads
the defect, and changing any chosen edge lift changes the cocycle
by a coboundary. Equivalently, on a sphere in the plus space this
is the connecting loop in the homotopy fibre, with degree one.
The map $E\to A$ acts by the identity on this $K_2$.

For distinct indices $i,j$, denote the elementary generators of the
stable Steinberg group by $x_{ij}(v)$. For $v$ a unit set
\[
 w_{ij}(v)=x_{ij}(v)x_{ji}(-v^{-1})x_{ij}(v),
 \qquad h_{ij}(v)=w_{ij}(v)w_{ij}(-1).
\]
The latter lifts the diagonal with entries $v,v^{-1}$ in slots
$i,j$, as multiplication of the elementary matrices shows. Take lifts $h_{12}(x)$ and
$h_{13}(y)h_{23}(y)^{-1}$. These have the required diagonal images.
The commutators are central, and $h_{12}(x)$ differs from
$h_{21}(x^{-1})$ by a central element. With the commutator convention $[g,h]=ghg^{-1}h^{-1}$ and additive
notation for the central kernel, \cite[III, Ex.~5.10.1 and IV, Ex.~1.10.1]{We} gives
\[
 \begin{aligned}
 [h_{12}(x),h_{13}(y)h_{23}(y)^{-1}]
   &=[h_{12}(x),h_{13}(y)]-[h_{21}(x^{-1}),h_{23}(y)]\\
   &=\{x,y\}-\{x^{-1},y\}=2\{x,y\}.
 \end{aligned}
\]
Thus $\mathcal L_\ell(\gamma)=\pm2$, with the same absolute
coefficient as for $\beta$. The shuffle represents the fundamental
class once. The two diagonal entries account for the factor two.

The same cycle can be formed after changing both characters by
Laurent monomials. The following formula describes exactly how the
two evaluations scale and makes it possible to check the orientation
on a large family of examples.

\begin{corollary}[Monomial changes of the two generators]\label{cor:allpairs}
Fix $\ell$ as above. For integers $a,b,c,d$ with $ad-bc\ne0$, form
the same cycle $z(x,y)$ over $\Q(t)$ using
$x=t^a\ell^b$ and $y=t^c\ell^d$. Then
\[
 \operatorname{ord}_\ell\partial_t\langle\beta,z(x,y)\rangle
       =-2(ad-bc),\qquad
 \operatorname{ord}_\ell\partial_t\langle\gamma,z(x,y)\rangle
       =\pm2(ad-bc)
\]
with a single orientation sign in the second formula.
\end{corollary}
\begin{proof}
Use the leading coefficient $f_0$ and the order $\nu(f)$ from
Proposition~\ref{prop:coordinate}. Put
$\nu_\ell(f)=(\nu(f),\operatorname{ord}_\ell f_0)$ with lexicographic
order. This is a valuation. Indeed the leading term of a product is
the product of the leading terms. For a nonzero sum the first
coordinate can increase by cancellation, and if it does not, the
second coordinate satisfies the valuation inequality in $\Q$.
The residue formula gives
$\operatorname{ord}_\ell\partial_t\{f,g\}=\det(\nu_\ell(f),\nu_\ell(g))$.
Write $P_x=(a,b)$ and $P_y=(c,d)$. The vectors $P_x,P_y,P_x+P_y$
are nonzero because $ad-bc\ne0$. Thus $s^{-1}$ and $s$ have
distinct values for $s=x,y,xy$, giving $\kappa_s\ne0$ and
$\nu_\ell(\kappa_s)=\min(\nu_\ell(s),-\nu_\ell(s))$.
Write $\nu_\ell(\kappa_x)=\alpha P_x$, $\nu_\ell(\kappa_y)=\rho P_y$ and
$\nu_\ell(\kappa_{xy})=\tau(P_x+P_y)$ with $\alpha,\rho,\tau\in\{1,-1\}$.
The cyclic sum of the three determinants in the order
$\kappa_x,\kappa_{xy},\kappa_y$ is
\[
        \big(\tau(\alpha+\rho)-\alpha\rho\big)\det(P_x,P_y).
\]
Its coefficient is one. Indeed either $\alpha=-\rho$ or all three
signs coincide, since the positive cone is closed under addition.
The reversed triangle and the Hom sign give the first formula.
For the second, the two diagonal characters have value vectors
$(P_x,P_y)$ and $(-P_x,-P_y)$ and contribute equally. The common sign is
the orientation of the same smash quotient in every case.
\end{proof}

Either calibration determines the ratio before we choose the field
on which to evaluate three-cycles. This order of operations is
essential. The residue computation takes place in characteristic
zero, but the equality it detects belongs to the cohomology of
$Y_\bullet$ over $\Z$. We can now apply it simultaneously to
fields of different characteristics.

\section{Uniformity and integral consequences}\label{sec:end}
The degree-two calculation has fixed the ratio of two universal
classes. To recover the endomorphism $A_F$ we now use the degree-three
evaluation from Section~\ref{sec:taut}. We must check that the
comparison gives the same sign in unrelated fields and that a
rational calculation implies an integral identity.

\subsection{One sign in every field}\label{sec:uniform}
The first point is most transparent on a finite collection of fields.
The comparison takes place in a common diagram before there is any
need to choose a homology class in one of its fields.

\begin{proof}[Proof of Theorem~\ref{ma}]\label{pf:main}
Take any finite list of infinite fields in the same test category
as $\Q(x,y)$ and $\Q(t)$, with the schemes used above. Let $F$ be a field on
the list. By either Proposition~\ref{prop:torus} or Proposition~\ref{prop:coordinate} we have
$\beta=c_0\gamma$ with $c_0\in\{1,-1\}$ before evaluating at any
field on the list. The sign in Proposition~\ref{prop:ordinaryBDG}
is fixed throughout the same diagram.

Let $z=\sum_i n_i y_i$ be a rational three-cycle of generic frames
modulo left translation. To use Proposition~\ref{prop:ordinaryBDG}
we first verify its cycle condition. With $u_i=u(y_i)$ we have
\[
 d\left(\sum_i n_i b(u_i)\right)
 =\sum_i n_i\,u_i\wedge(1-u_i)
 =\langle\delta h,z\rangle_{\rm face}
 =\langle h,\partial z\rangle_{\rm face}=0.
\]
Here the subscript indicates the ordinary alternating face pairing,
before the sign of the total complex is inserted. In particular the
argument of $\iota_F^{-1}$ below lies in its domain by
\eqref{eq:ordinaryT}. On this same cycle the two evaluations give
\[
\begin{split}
 c_0 p_F([z])&=\langle\beta,z\rangle\\
 &=-\iota_F^{-1}\left(\sum_i n_i b(u(y_i))\right)\\
 &=-\epsilon_{\rm rel}(\psi_{F,\rm tf}q_F)_{\Q}
             \left(\sum_i n_i[u(y_i)]\right)
 =\epsilon_{\rm rel}(A_F)_{\Q}\,p_F([z]).
\end{split}
\]
We used \eqref{eq:ordinaryeval}, Proposition~\ref{prop:ordinaryBDG}
and Lemmas~\ref{lem:taut} and~\ref{lem:sus}. The sign from
\eqref{eq:ordinaryeval} cancels the sign from complementation
$[1-u_i]=-[u_i]$ in the rational pre-Bloch group. For any
$x\in\mathcal K(F)_\Q$, choose $[z]$ with $p_F([z])=x$ using
Lemma~\ref{lem:sus}. Since $\epsilon_{\rm rel}^2=1$, this gives
$(A_F)_{\Q}x=\epsilon_{\rm rel}c_0x$.

To pass from a finite list to all infinite fields, let $\mathcal E_F\subset\{1,-1\}$
be the signs giving this equality for the original rationalized
maps at $F$, with their localization convention fixed. We just
proved that any two such sets meet, by using a common category for
the two fields. If some $\mathcal E_F$ is a singleton, its member works
everywhere. Otherwise both signs work everywhere. This argument
does not require a single small category containing all fields.
It also deals with a different choice of resolution on each small
category. Equivalently one may keep $\Q(i)$ on every list. Its
nonzero rational group, by \cite[Ex.~3.1]{D},
distinguishes the signs without a choice of integral generator.

Fix the resulting $\epsilon$. For $a\in\mathcal K(F)$ the difference
$A_F(a)-\epsilon a$ maps to zero after rationalization. The kernel
of rationalization of an abelian group is its torsion subgroup.
Thus $A_F(a)=\epsilon a$, without any finite generation assumption.
This proves Theorem~\ref{ma}. Over finite fields the convention of
\cite[\S3.5]{D} makes the assertion on torsion-free groups vacuous.
\end{proof}

The rational comparison gave equality of two endomorphisms which
were already defined on the integral quotient. This is what allowed
us to descend the identity. Equality of ranks would not have sufficed.

\subsection{The inverse and the integral index}\label{sec:inverse}
We can now solve for the relative arrow. This also determines how a
transfer map behaves when expressed in Bloch symbols.

\begin{proof}[Proof of Corollary~\ref{mb}]
Both $s_F$ and $q_F$ are isomorphisms modulo torsion. Apply
Theorem~\ref{ma}. Right composition with $(q_Fs_F)^{-1}$
gives $\psi_{F,\rm tf}=\epsilon(q_Fs_F)^{-1}$. In particular the
map from the modified group before removing torsion has kernel
exactly $\overline B(F)_{\rm tors}$ and image all of $\mathcal K(F)$.
For a finite extension $L/F$, let $\operatorname{Tr}_{L/F}$ denote
the transfer on $\mathcal K$ induced by restriction of scalars.
Its existence on this quotient is proved independently in
Section~\ref{sec:transfer}. Put $j_F^{\rm B}=q_Fs_F$. Substituting
the formulas at both ends yields
\[
 \psi_{F,\rm tf}^{-1}\operatorname{Tr}_{L/F}\psi_{L,\rm tf}
 =\epsilon^2 j_F^{\rm B}\operatorname{Tr}_{L/F}(j_L^{\rm B})^{-1}
 =j_F^{\rm B}\operatorname{Tr}_{L/F}(j_L^{\rm B})^{-1}.
\]
This proves Corollary~\ref{mb}.
\end{proof}

Thus the index is one regardless of orientation. In particular the
transfer formula can be used before the signed calculation in
Appendix~\ref{sec:sign}. We next check its functorial properties and
then return to symbols that need not be cycles.

\section{Transfer and the rational presentation}\label{sec:conseq}
The comparison has consequences on both sides of the construction.
On the $K$-theory side one can transport restriction of scalars to
the modified Bloch group. On the symbol side one can recover the
whole rational pre-Bloch group by retaining the exterior boundary.

\subsection{Transfer}\label{sec:transfer}
For an inclusion of fields $F\subset L$ write
$\operatorname{res}_{L/F}$ for extension of scalars, or equivalently
the map induced on symbols, by naturality. When $L/F$ is finite,
the map in the other direction comes from the exact functor that
views an $L$-vector space as an $F$-vector space. We first check
that its effect on $K_3$ preserves decomposable classes. This check
is independent of either identification in Corollary~\ref{mb}.

\begin{proposition}[Transfer and multiplicities]\label{prop:tr}
Let $L/F$ be a finite extension of infinite fields. Restriction of
scalars induces a transfer on $\mathcal K$. Its transport
$t_{L/F}:\overline\Lambda(L)\to \overline\Lambda(F)$ is transitive and
$t_{L/F}\operatorname{res}_{L/F}=[L:F]\mathrm{id}$. For an extension $F'/F$,
write $L\otimes_F F'=\prod_i A_i$ with local Artin factors of
length $e_i$ and residue fields $L_i$. Then
\[
 \operatorname{res}_{F'/F} t_{L/F}
      =\sum_i e_i t_{L_i/F'}\operatorname{res}_{L_i/L}.
\]
\end{proposition}
\begin{proof}
We justify the descent of transfer to the indecomposable quotient.
By a tower it suffices to treat $L=F[t]/(P)$ for monic irreducible
$P$. Represent three nonzero elements by $a,b,c$ of degree less
than $\deg P$. In $K_4(F(t))$ the product $\{a,b,c,P\}$ has residue
at $P$ the given triple product up to sign. Other residues occur at
infinity or at points of smaller degree. They are sums of products
of three units in the residue field by the following calculation. Write each entry as a unit times a
power of a uniformizer $\varpi$. Multilinearity and
$\{\varpi,\varpi\}=\{\varpi,-1\}$ reduce each term, up to a sign,
to a product with at most one $\varpi$. All-unit terms extend over
the local ring. On a remaining term the localization product rule
gives the product of the three reduced units, up to sign.
At $P$ the three entries $a,b,c$ are units and $P$ occurs once,
so the specified residue has multiplicity one.
For $X=\mathbb P^1_F$, localization and d\'evissage give the
exact segment \cite[V, (9.4), $i=1$, $n=3$]{We}
\[
 K_4(F(t))\xrightarrow{\oplus\partial_x}
 \bigoplus_{x\in X^{(1)}}K_3(\kappa(x))
 \xrightarrow{\sum (i_x)_*}G_3(X),
\]
where $X^{(1)}$ is the set of closed points, $\kappa(x)$ is the residue field, $G_j$ denotes the $K$-group of coherent sheaves and $i_x$ is
the closed immersion. Apply proper pushforward for $X\to\operatorname{Spec}F$
\cite[V, Prop.~3.7]{We}. Its composite with $(i_x)_*$ is restriction
of scalars from $\kappa(x)$, so the sum of transfers of the residues is zero. Induction on the degree starting at one
proves that restriction of scalars preserves decomposables.
Thus transfer descends and the agreement in Corollary~\ref{mb} applies.

All these maps preserve torsion. Composition of restriction-of-scalars
functors proves transitivity. An $F$-basis of $L$ identifies
$V_0\mapsto L\otimes_F V_0$, viewed over $F$, with the direct sum of
$[L:F]$ copies of $V_0$. Additivity gives
the degree formula. For an $L$-space $V_0$ there is a natural isomorphism of
$F'$-spaces
\[
 (L\otimes_F F')\otimes_L V_0\longrightarrow F'\otimes_F V_0,\qquad
 (\ell\otimes a)\otimes v\longmapsto a\otimes\ell v,
\]
whose inverse sends $a\otimes v$ to $(1\otimes a)\otimes v$.
Thus extension of scalars after restriction of scalars
is tensoring with $L\otimes_F F'$ as an $(F',L)$-bimodule. Filter
each $A_i$ by a composition series of ideals. Each successive quotient
is $L_i$ as a bimodule. Tensoring over the field $L$ is exact, so
additivity gives the formula already on $K_3$ and then on $\overline\Lambda$.
This proof includes inseparable extensions.
\end{proof}

\begin{remark}
If $L/F$ is finite Galois, restriction identifies $\overline\Lambda(F)$ with a subgroup of
$\overline\Lambda(L)^{\operatorname{Gal}(L/F)}$ whose cokernel is killed by $[L:F]$.
Indeed the base change to $L$ makes the composite
$\operatorname{res}_{L/F}t_{L/F}$ the sum over the Galois group,
which multiplies invariant elements by $[L:F]$. For a finite purely
inseparable extension the tensor product $L\otimes_F L$ has one factor with
residue field $L$ and length $[L:F]$. Indeed the kernel of
multiplication is generated by the differences $a\otimes1-1\otimes a$
for generators $a$ of $L/F$. Each such difference is nilpotent,
since some power of $a$ with exponent a power of the characteristic
lies in $F$. The length follows by counting dimensions over $L$.
Both maps from $L$ to the residue field are the identity. Thus
$\operatorname{res}_{L/F}t_{L/F}=[L:F]\mathrm{id}$ and the cokernel of
$\overline\Lambda(F)\to \overline\Lambda(L)$ is killed by $[L:F]$. This implies surjectivity
after inverting $[L:F]$ and makes no claim of integral surjectivity. In each case injectivity follows from torsion-freeness
and the degree formula.
\end{remark}

The length factors thus bound the possible failure of descent
along inseparable extensions. We next change the question from
transporting cycles to describing symbols with arbitrary boundary.

\subsection{The whole rational presentation}
Transfer concerns classes with zero boundary. To identify the
larger group $T(F)$, we must also account for the possible nonzero
boundaries. We begin by lifting the defining relation
\eqref{eq:fiveintro} to $T(F)$ for arbitrary distinct $x,y\in F^\flat$.
The claim is that the expression
\[
 b(x)-b(y)+b(y/x)-b((1-x^{-1})/(1-y^{-1}))+b((1-x)/(1-y))
\]
vanishes. Work first over the open of $\mathbb A^2_\Z$ inverting
$x,y,1-x,1-y,x-y$. Denoting these five units additively by
$X,Y,A_0,B_0,D_0$, use
\[
 1-y/x=(x-y)/x,\qquad
 1-\frac{y(1-x)}{x(1-y)}=\frac{x-y}{x(1-y)},\qquad
 1-\frac{1-x}{1-y}=\frac{x-y}{1-y}.
\]
Substitution into $db(a)=a\wedge(1-a)$ gives the boundary
\[
\begin{split}
 X\wedge A_0-Y\wedge B_0+(Y-X)\wedge(D_0-X)
 &-(Y-X+A_0-B_0)\wedge(D_0-X-B_0)\\
 &+(A_0-B_0)\wedge(D_0-B_0)=0 .
\end{split}
\]
Indeed, the terms involving $D_0$ cancel because their combined
coefficient is $(Y-X)-(Y-X+A_0-B_0)+(A_0-B_0)$. In the remaining
sum the terms involving $X$ or $Y$ cancel by antisymmetry and
the two $A_0\wedge B_0$ terms have opposite signs. This open is
obtained by first removing $0,1$ in the $x$-line and then the
three disjoint sections $0,1,x$ in the $y$-line. Thus $H^1A$ vanishes
there by Lemma~\ref{lem:ore} and \eqref{eq:ordinaryA}. The kernel of
$d$ in \eqref{eq:ordinaryT} is therefore zero on the open. Pullback proves the
relation even at algebraically dependent arguments. Together with
\eqref{eq:ordinaryinv} and the formula for $\overline\lambda j$ this
also checks the vanishing of the relative construction on relations
after correction. Its target modulo torsion detects this vanishing
rationally, as needed in \cite[proof of Thm.~3.25]{D}.

The relation gives a homomorphism on the whole presentation.
We can test it separately on the cycles and on the exterior
boundaries, since the comparison in Section~\ref{sec:end} now
identifies its kernel term.

\begin{corollary}\label{cor:present}
For every infinite field the rational pre-Bloch group is canonically
isomorphic to $T(F)$ via $[a]\mapsto b(a)$. With the notation of
Proposition~\ref{prop:ordinaryBDG} it is also isomorphic to $C_F/N$
by $[a]\mapsto v_a\bmod N$.
\end{corollary}
\begin{proof}
For $R_F=\ker(W(F)\to K_2(F)_{\Q})$, Matsumoto's presentation
gives the exact sequence
\[
 0\longrightarrow B(F)_{\Q}\longrightarrow
 \mathfrak p(F)_{\Q}\xrightarrow{\partial}R_F\longrightarrow0 ,
\]
where $\mathfrak p(F)$ is the pre-Bloch group. The five-term
calculation defines the map $[a]\mapsto b(a)$ to $T(F)$. Its
map on $R_F$ is the identity, and its map on the kernel is an
isomorphism by Proposition~\ref{prop:ordinaryBDG} and
Corollary~\ref{mb}. This proves the first assertion by
\eqref{eq:ordinaryT}. The isomorphism $C_F/N\to T(F)$ of
Corollary~\ref{cor:ext}, multiplied by $-\epsilon_1$, takes the
class of $v_a$ to $b(a)$. Its inverse gives the second assertion.
\end{proof}

This identifies the classes used in the relative construction even
away from the kernel of the exterior boundary. Rational coefficients
enter the argument at this stage. It is useful to separate this
conclusion from the integral assertion on cycles.

\section{Scope of the comparison}\label{sec:scope}
Three passages in the proof discard different information.
Rationalization forgets torsion, enlarging a puncture set can kill
an endpoint class, and evaluation at one complex place can lose
information about other places. The statements at the beginning
of the paper specify which of these passages each conclusion uses.
\subsection{Integral consequences and open questions}
The comparison holds without restrictions on transcendence degree,
cardinality or the number of complex embeddings. In particular,
for any number field the prescribed relative map has image of index
one in $\mathcal K(F)$. A particular finite collection of cycles
may still generate a proper sublattice. The result does not identify
the torsion extensions in the two constructions. For instance, even
on $\Z\oplus\Z/2$, the maps $(n,a)\mapsto(n,a)$ and
$(n,a)\mapsto(n,0)$ agree on the torsion-free quotient.
Theorem~\ref{ma} permits either initial sign of the relative boundary
as in \cite[Rem.~3.34]{D}. Corollary~\ref{md} singles out one of them.

Two questions remain outside these conclusions. Is there a compatible
description of the torsion extensions before passing to the indicated
quotients? Under what assumptions can the fixed-puncture comparison
be made integrally, or with nonconstant right factors? The proof in
Appendix~\ref{sec:fixed} divides by an integer that kills a torsion
unit and varies a constant on an auxiliary Laurent base. Neither
step supplies those extensions. The computations below test the
specific formulas on which the present comparison rests.

\section{Code and reproducibility}\label{sec:code}
The proofs are independent of computation. The public reproducibility
archive is available at Zenodo, DOI
\href{https://doi.org/10.5281/zenodo.25729172}{10.5281/zenodo.25729172}.
It contains the source, programs, expected outputs and a SHA-256 manifest.
Run \texttt{python3 verify.py} at its root with the dependencies in
\texttt{requirements.txt} and a C++17 compiler. The Python scripts check the alternating face matrix, the five-term
boundaries, the exterior identity on the torus and the matrix
identities in the appendix. In the last check, a matrix equality
alone cannot identify a central element in the Steinberg group.

For a separate test, let $X,Y$ be independent variables over $\Q$ and $a,b,c,d$ be integers with $ad-bc\ne0$. Replace $x,y$ by $X^aY^b,X^cY^d$.
Take the $X$-adic valuation followed by the $Y$-adic valuation of
the leading coefficient. For a nonconstant monomial $t$ of value $v$,
the value of $t^{-1}-t$ is $\min(v,-v)$ in lexicographic order.
Corollary~\ref{cor:allpairs} applies verbatim to this ordered
valuation, with $\operatorname{ord}_Y\partial_X$ in place of
$\operatorname{ord}_\ell\partial_t$. The determinant pairing in frame order
gives $2(ad-bc)$ before the Hom conversion. With the convention
of Section~\ref{sec:oeval}, the corresponding evaluation of $\beta$
is $-2(ad-bc)$. The stored counters test the first convention.
In fact the pairing kills $t\wedge(1-t)$ since the two values
are either equal or one is zero. For $|a|,|b|,|c|,|d|\le64$ the
original CPU and CUDA logs agree on all
$276\,704\,384$ nonsingular matrices, excluding $218\,497$ singular
ones. With $\varphi$ denoting Euler's totient function, the number of singular matrices for an integer bound $B\ge1$ is
\[
 \#\mathrm{singular}=2(2B+1)^2-1+
     16\sum_{j=1}^B\varphi(j)\lfloor B/j\rfloor^2 .
\]
The first term counts matrices with a zero row. Each unoriented
primitive direction of maximum norm $j$ contributes
$(2\lfloor B/j\rfloor)^2$ pairs of nonzero rows. There are
$4\varphi(j)$ such directions, by counting coprime points on the
boundary of the square and identifying antipodes, also for $j=1$. Adding the triangles, dropping one character or replacing
the middle edge by the first gave a discrepancy in every nonsingular
case. The additional scripts check the two iterated residues,
the endpoint identities in the Laurent comparison, the one-variable
valuation and the arithmetic normalization in Appendix~\ref{sec:arith}.
The arithmetic comparison at 90 decimal digits is a numerical diagnostic.
The CUDA record is historical. The CPU implementations
\texttt{count.cpp} and \texttt{torus\_cpu.cpp} test the same box.
The checks in \texttt{pairs.py} exercise the lifting argument in
Appendix~\ref{sec:fixed}. The scripts \texttt{sign.py} and
\texttt{orientation.py} test the ordered trace, the projective charts
and the orientation in Appendix~\ref{sec:sign}.
The CPU programs and the Python checks were rerun for this version.
These tests check signs and multiplicities in formulas. They do not check a statement about homology or the
naturality of a relative product.

The appendices give mathematical checks of a different kind.
Appendices~\ref{sec:Steinberg-defect} and~\ref{sec:arith} offer
other ways to determine the scalar. Appendices~\ref{sec:fixed}
and~\ref{sec:sign} explain the two refinements concerning punctures
and orientation.

\section*{Provenance}
The authors used OpenAI ChatGPT and Codex during mathematical development,
literature searches, drafting and computational checks. Parts of the
argument were reviewed by the authors. The proofs have not been
formalized in a proof assistant.

\appendix

\section{An independent comparison on the two-skeleton}\label{sec:Steinberg-defect}
The degree-two calculation in Section~\ref{sec:torus} detects the
two classes on a single commuting pair. We can also compare them
on the universal triangle itself. Each of its edges admits an
elementary factorization. The three factorizations need not compose
in the Steinberg group, and their failure to do so records the
$K_2$-class of the triangle. We show that this class is the cup
image of the same exterior expression that defines $\beta$. This
gives a proof independent of the dimension calculation and the test
field.

On the open where the lower left entry is invertible, the formula
is the classical lower-left-entry cocycle, with the conventions of Matsumoto \cite[Cor.~5.12]{Mats} and
Li \cite[(4.4) and Rem.~4.2.1]{Li}. We verify the word directly over the
coordinate ring to identify the specific universal class. All group
words are computed in the stable group. Only its central kernel is
subsequently tensored with $\Q$.

\begin{proposition}\label{prop:Steinberg-defect}
After one choice of orientation, the rank-corrected class $\gamma$
and the class $\beta$ agree in $H^4 C(Y_\bullet,A)$.
\end{proposition}
\begin{proof}
\emph{Reduction to a single triangle.}
Filter the cochain complex by the minimum simplicial degree of its
components. On $Y_p$ one has $H^j A(Y_p)=0$ for $j\leq1$.
The filtration starting in column three therefore has zero $H^4$.
Indeed its first page has no term of total degree four, and the
bounded cohomological range of $A$ gives convergence by replacing it
with its bounded truncation. Writing $Y_{\le j}$ for the truncation in
simplicial degrees at most $j$, the short exact sequence of cochain
complexes for this filtration therefore gives an injection
\[
 H^4 C(Y_\bullet,A)\longrightarrow H^4 C(Y_{\le 2},A).
\]
A class trivialized on
the one-skeleton restricts on the two-skeleton to the image of an
element of $H^2A(Y_2)=K_2(Y_2)_{\Q}$, by the relative sequence of
the two skeleta. For $\beta$ the evident trivialization gives the
cup image of $H(e_{01},e_{02},e_{12})$, up to the sign converting
the total complex to the Hom complex.

\emph{Reading the relative class of $\gamma$ as a central element.}
For a commutative ring $L$ write $\mathrm{E}_{\rm el}(L)$ for the
stable elementary group and $\operatorname{St}(L)$ for the stable
Steinberg group. Let $\mathcal F_L$ be the homotopy fibre of
$B\mathrm{GL}(L)\to B\mathrm{GL}(L)^+$. Its homotopy sequence gives
\[
 1\longrightarrow K_2(L)\longrightarrow\pi_1\mathcal F_L
 \longrightarrow\mathrm{E}_{\rm el}(L)\longrightarrow 1.
\]
Here $\pi_2 B\mathrm{GL}(L)=0$ and $\pi_2 B\mathrm{GL}(L)^+=K_2(L)$.
This is the universal central extension, so
$\pi_1\mathcal F_L\simeq\operatorname{St}(L)$ over $\mathrm{E}_{\rm el}(L)$
by \cite[III, Thm.~5.5 and IV, Prop.~1.7 and Cor.~1.7.1]{We}.
The identification is natural. For each change of rings, the two
induced homomorphisms from the original Steinberg group into the
new extension differ by a homomorphism from a perfect group to an
abelian central kernel. That homomorphism is trivial. Equivalently one can use the
rank-zero component of the group completion as the target.

An element of this extension over an elementary matrix $g$ specifies
a filling of the edge labelled by $g$ in the target, up to homotopy
relative to its boundary. In fact a loop in the homotopy fibre is a
loop in the source and a based null-homotopy of its image. The loop
in the source may be fixed to the given bar edge since the source is
aspherical. For a universal triangle $(g_0,g_1,g_2)$
the edge labels in bar order are
\[
 g=g_0^{-1}g_1,\qquad g'=g_1^{-1}g_2,\qquad gg'=g_0^{-1}g_2.
\]
Each has invertible lower left entry, so the factorization below
applies. Choose the lift $\widetilde g$ given by that factorization
on the universal edge over $\mathcal O(Y_1)$ and pull it back to all
three edges over $\mathcal O(Y_2)$. This gives a trivialization on the one-skeleton
because the edge is represented by $Y_1$ with both ends at the
basepoint. With the vertex fixed, the difference of two such
fillings is a sphere over $Y_1$, and $K_2(Y_1)_{\Q}=0$ by
Lemma~\ref{lem:ore}. Thus no ambiguity from this choice survives
in the rational relative class. Here we use the stabilized
rank-zero group completion of Section~\ref{sec:taut}. The quotient
of the two-skeleton by the one-skeleton is
$h_{Y_2,+}\wedge S^2$ in pointed presheaves, by the attachment of
the represented two-simplex along its boundary. Yoneda and
suspension thus evaluate the relative class on the universal
capped triangle over $Y_2$. The attaching two-simplex is the bar triangle $[g\mid g']$.
Capping its edges gives the element
\[
                 \widetilde g\,\widetilde {g'}\,(\widetilde{gg'})^{-1}
\]
of the central kernel up to the common boundary sign. Indeed the
product of two loops in the fibre concatenates their fillings, the
bar triangle replaces the concatenated bottom edges by $gg'$, and
the reverse filling of $gg'$ closes the sphere. This calculation
is the relative class under the chains adjunction, since on a
two-sphere evaluation on the fundamental class is the map on
$\pi_2$. Rationalization followed by $E\to A$ induces the usual
map to $K_2(L)_{\Q}$ in this degree for $L=\mathcal O(Y_2)$, by
Lemma~\ref{lem:coeff}.

\emph{The lift and the symbol convention.}
Write $x_{ij}(u)$ for the standard generators of $\operatorname{St}(L)$,
where $i\ne j$ and $u\in L$. For a unit $t$ put
\[
 w_{ij}(t)=x_{ij}(t)x_{ji}(-t^{-1})x_{ij}(t),\qquad
 h_{ij}(t)=w_{ij}(t)w_{ij}(-1).
\]
Abbreviate $x=x_{12}$, $y=x_{21}$, $w=w_{12}$ and $h_0=h_{12}$.
For $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
of determinant one with $c$ invertible, set
\[
            \widetilde g=x(a/c)w(-1/c)x(d/c).
\]
Indeed the elementary image of $x(\alpha)w(t)x(\nu)$ is
\[
 \begin{pmatrix}
  -\alpha/t & t-\alpha\nu/t\\
  -1/t & -\nu/t
 \end{pmatrix}.
\]
Its lower left, upper left and lower right entries determine
$t,\alpha,\nu$ uniquely. The remaining entry is forced by the
determinant. This also verifies that $\widetilde g$ is a lift of $g$.

We use the elementary conjugation
relations of \cite[III, Ex.~5.8]{We}. For units $l,n\in L^\times$ and
commutator $[X,Y]=XYX^{-1}Y^{-1}$ one has
\[
 \kappa_{\rm St}(l,n):=h_0(l)h_0(n)h_0(ln)^{-1}
          =[h_{12}(l),h_{13}(n)].
\]
Indeed conjugation by $h_{13}(n)$ takes $h_{12}(l)$ to
$w(nl)w(-n)=h_0(nl)h_0(n)^{-1}$. The right side of the commutator
formula is the product of the two units in $K_2$ by \cite[III, Def.~5.10 and Example~5.10.1, IV, Thm.~1.10 and Example~1.10.1]{We}.
The reversed word $h_0(ln)h_0(n)^{-1}h_0(l)^{-1}$ in
Exercise~5.9 of the online Chapter~III of \cite{We} is its inverse.
The conjugation computation fixes our choice.
In particular $\kappa_{\rm St}$ is bilinear, alternating after rationalization,
and terms involving $-1$ vanish there.

\emph{Multiplication of the three lifts.}
Use primed entries $a',b',c',d'$ for $g'$ and set
$c_1=c$, $c_2=c'$, $c_3=ca'+dc'$. Since
$\det(g_i)=1$, the lower left entry of $g_i^{-1}g_j$ is
$\det(v_i,v_j)$. Thus $c_1,c_2,c_3$ are the units
$\Delta_{01},\Delta_{12},\Delta_{02}$, respectively. Write
\[
 t=-1/c_1,\qquad s'=-1/c_2,\qquad
 m=d/c_1+a'/c_2=c_3/(c_1c_2),\qquad v=t^2/m.
\]
In the middle of the product of the two lifts,
\[
 w(t)x(m)w(s')=x(-v)w(v)w(t)w(s')x(-(s')^2/m).
\]
Indeed $w(t)x(m)w(t)^{-1}=y(-1/v)=x(-v)w(v)x(-v)$,
and conjugation by $w(t)w(s')$ scales the upper parameter by
$t^2/(s')^2$. To see the last parameter explicitly, moving
$x(-v)$ to the right through that product replaces $-v$ by
$-v(s')^2/t^2=-(s')^2/m$.
Conjugating the defining word for $w(t)$ by $w(1)$ gives
$y(-t)x(t^{-1})y(-t)=w_{21}(-t)=w(t^{-1})$
by \cite[III, Ex.~5.8(a),(c)--(e)]{We}. It follows that
$w(1)h_0(t)w(1)^{-1}=h_0(t^{-1})$. Using
$w(t)=h_0(t)w(1)$ and $w(1)^2=h_0(-1)^{-1}$ gives
\[
 w(v)w(t)w(s')=h_0(v)h_0(t^{-1})h_0(-1)^{-1}h_0(s')w(1).
\]
Their product modulo the centre is represented by
$w(-vs'/t)=w(-1/c_3)$. The outer unipotent parameters combine
to those of $\widetilde{gg'}$. In fact
\[
 \frac{a}{c_1}-v=\frac{aa'+bc'}{c_3},\qquad
 \frac{d'}{c_2}-\frac{(s')^2}{m}=\frac{cb'+dd'}{c_3},
\]
by $ad-bc=a'd'-b'c'=1$.
Using $h_0(-1)^{-1}=\kappa_{\rm St}(-1,-1)^{-1}h_0(-1)$, the central factor
before rationalization is
\[
 \kappa_{\rm St}(v,t^{-1})\,\kappa_{\rm St}(-1,-1)^{-1}\,\kappa_{\rm St}(v/t,-1)\,\kappa_{\rm St}(-v/t,s').
\]
Consequently, in additive notation for the rational central kernel,
the defect is
\[
        \kappa_{\rm St}(v,t^{-1})+\kappa_{\rm St}(v/t,s').
\]
Indeed $\kappa_{\rm St}(-v/t,s')=\kappa_{\rm St}(-1,s')+\kappa_{\rm St}(v/t,s')$ in this
notation, and every term with an argument $-1$ is killed by two.
Put $C_i=[c_i]_1$ in the rational unit group. The equalities
$v=c_2/(c_1c_3)$, $t^{-1}=-c_1$ and $s'=-1/c_2$ identify the
defect with the cup image of
\[
\begin{aligned}
 (-C_1+C_2-C_3)\wedge C_1+(C_2-C_3)\wedge(-C_2)
   &=C_1\wedge C_3+C_3\wedge C_2+C_2\wedge C_1\\
   &=H(e_{01},e_{02},e_{12}).
\end{aligned}
\]
Equivalently, the result is $-\{c_1/c_3,c_2/c_3\}$, in agreement
over a field with \cite[(4.4), Rem.~4.2.1]{Li}. The computation
above takes place over the coordinate ring.
This identifies the two relative classes up to one orientation sign.
The injection from the first paragraph gives the assertion on the
whole semisimplicial scheme. All choices were made before evaluation
at a field.
\end{proof}

The computation compares the universal classes without evaluating a
regulator. Combined with Proposition~\ref{prop:ordinaryBDG} and
Lemmas~\ref{lem:taut} and~\ref{lem:sus}, it gives the scalar assertion
of Theorem~\ref{ma} by the argument of Section~\ref{sec:end}. The
remaining freedom is one orientation sign, which
Appendix~\ref{sec:sign} fixes in regulator coordinates.

\section{An arithmetic calibration and a short number-field proof}\label{sec:arith}
This appendix gives two uses of a single calculation at discriminant
$-3$. The first substitutes for Section~\ref{sec:torus} in the
argument with frames. The second proves the assertion for number
fields using continuous cohomology. Neither uses Theorem~\ref{ma}
or Corollary~\ref{mb} as an input.

\subsection{The integral calculation in rank one}
In rank one it is enough to evaluate the regulator on one nonzero
class to test the scalar.
To determine its absolute value over $\Z$, we must also know the
covolume of the target. We first put both numbers in the same
coordinate.

Recall $P_F=\psi_{F,\rm tf}q_F$, $A_F=P_Fs_F$ and
$\Lambda(F)=B(F)_{\rm tf}$. For a number field and an embedding
$\sigma:F\hookrightarrow\mathbb C$, write $r_\sigma$ for the
coefficient of $2\pi i$ in the Beilinson regulator in $\mathbb R(1)$.
Choose one embedding per complex conjugate pair. Let $R_2(F)$ be
the covolume of the image of $K_3(\mathcal O_F)_{\rm tf}$ under
the tuple of these real coordinates, as in
\cite[Thm.~2.1(iii)--(iv)]{D}. For a Bloch cycle $b$ we use the
sum $D_\sigma(b)$ of Section~\ref{sec:questions}. The forward regulator formula
\cite[Thms.~3.4(iii) and 3.25]{D} gives
\begin{equation}\label{eq:forward}
        r_\sigma(P_F b)=\eta\, D_\sigma(b)/(2\pi)
          \qquad(\eta\in\{1,-1\})
\end{equation}
with one sign. In particular it uses no assumption on the index.
For number fields we use the identifications
$K_3(\mathcal O_F)_{\rm tf}=K_3(F)_{\rm tf}=\mathcal K(F)$.
For the first, localization gives a surjection on $K_3$ because
the residue fields have zero $K_2$. Its kernel is an image of the
direct sum of their finite $K_3$ groups, hence is torsion. The second uses the torsion of the
Milnor image \cite[\S3.1.1]{D}.

The rank-one example is already implicit in \cite[Thm.~4.7(i),
Cor.~4.10(i) and the exceptional case in \S5.2]{D}. The tetrahedron
for discriminant $-3$ has stabilizer $A_4$, giving the coefficient
$24/12=2$ up to orientation. We give a covolume calculation to keep
track of the integral generator and of the factor in the regulator.

\begin{lemma}\label{lem:minus3}
Put $F_*=\Q(\sqrt{-3})$, $\xi=\exp(\pi i/3)$ and $x_*=2[\xi]$.
Then $x_*$ is a generator of $\Lambda(F_*)$ and $P_{F_*}x_*$
is a generator of $\mathcal K(F_*)$. In particular
$A_{F_*}=\epsilon_*\,\mathrm{id}$ for a sign $\epsilon_*$.
\end{lemma}
\begin{proof}
Since $1-\xi=\xi^{-1}$ and twice a diagonal tensor vanishes in
Suslin's signed tensor quotient, $2[\xi]$ is an integral cycle.
Both torsion-free groups have rank one by Borel's theorem and
Suslin's exact sequence. Put $d=D(\xi)$ for the displayed embedding.
Let $\chi=\chi_{-3}$ be the nontrivial Dirichlet character modulo
three. The absolutely convergent sine series gives
\[
 D(\xi^2)=\sum_{n\ge1}\frac{\sin(2\pi n/3)}{n^2}
   =\frac{\sqrt3}{2}L(2,\chi),\qquad d=\frac32D(\xi^2).
\]
Indeed $\sin(2\pi n/3)=(\sqrt3/2)\chi(n)$, and summing the even
terms gives $D(\xi)+D(-\xi)=D(\xi^2)/2$. Now use
$-\xi=\overline{\xi^2}$ and $D(\overline z)=-D(z)$.
The positive differences $(3j+1)^{-2}-(3j+2)^{-2}$ for $j\ge0$
give $L(2,\chi)>0$ and hence $d>0$.

The functional equation for the primitive odd character $\chi$
has sign $+1$ since the Gauss sum is $\xi^2-\xi^4=i\sqrt3$.
Thus
\[
 \mathcal L_\chi(s)=(3/\pi)^{(s+1)/2}
 \Gamma((s+1)/2)L(s,\chi)=\mathcal L_\chi(1-s).
\]
The gamma factor is $2/(s+1)+O(1)$ near $s=-1$. Finiteness of
$\mathcal L_\chi(2)$ forces $L(-1,\chi)=0$ and yields
\[
 2L'(-1,\chi)=\mathcal L_\chi(2)
   =(3/\pi)^{3/2}\Gamma(3/2)L(2,\chi)
   =\frac{3^{3/2}}{2\pi}L(2,\chi).
\]
Using $\zeta_{F_*}(s)=\zeta(s)L(s,\chi)$ and
$\zeta(-1)=-1/12$ we obtain
\[
  L'(-1,\chi)=d/\pi,\qquad |\zeta'_{F_*}(-1)|=d/(12\pi).
\]
Tate's tame-kernel calculation \cite{BassTate}, \cite[p.~429]{TateApp} gives
$|K_2(\mathcal O_{F_*})|=1$. One can check the relevant case from
the small-discriminant statement of \cite[\S6.3(b), p.~22]{BG}.
It suffices there to kill $\{-1,-1\}$. This symbol vanishes already
over the field, since $\xi^3=-1$ and
$\{\xi,\xi^{-1}\}=\{\xi,1-\xi\}=0$ imply
$\{-1,-1\}=9\{\xi,\xi\}=0$.
Localization injects $K_2(\mathcal O_{F_*})$ into $K_2(F_*)$
because the residue fields have zero $K_2$.
The unconditional imaginary quadratic formula
\cite[Cor.~2.6 and Ex.~2.7]{D} reads
$12|\zeta'_{F_*}(-1)|=|K_2(\mathcal O_{F_*})|R_2(F_*)$.
Combining it with \eqref{eq:forward} at $x_*$ gives
\[
 R_2(F_*)=12|\zeta'_{F_*}(-1)|=d/\pi
                 =|r_\sigma(P_{F_*}x_*)|.
\]
Thus the value equals the covolume in the same normalization.
In Borel coordinates both numbers would double
\cite[Rem.~2.5(i)]{D}. Write $x_*=m e_B$ and $P_{F_*}e_B=n e_K$
for integral generators $e_B$ and $e_K$. Then
\[
 |r_\sigma(P_{F_*}x_*)|
   =|mn|\,|r_\sigma(e_K)|=|mn|R_2(F_*).
\]
The covolume is positive, so $|mn|=1$. Both integers are units.
Since $s_{F_*}$ is already an integral isomorphism on the indicated
quotients, $P_{F_*}s_{F_*}$ is an automorphism of an infinite
cyclic group. This defines the sign $\epsilon_*$ uniquely.
\end{proof}

The calculation supplies both a primitive class and a common
reference sign. We now use the latter in two different comparison
arguments.

\subsection{A degree-three test for the universal classes}
A three-cycle over $F_*$ detects the same reduced cohomology line
that the commuting pair detects in degree two. This is why a
calculation in a single number field can say something about fields
of positive characteristic.

\begin{proposition}\label{prop:arith}
The calculations in Sections~\ref{sec:ordinary}--\ref{sec:taut}
and Lemma~\ref{lem:minus3} suffice to give
$A_F=\epsilon_*\,\mathrm{id}$ over every infinite field.
\end{proposition}
\begin{proof}
Use a common diagram for $F_*$ and $F$. For either field $L$,
Proposition~\ref{prop:ordinaryBDG}, \eqref{eq:ordinaryeval} and
Lemmas~\ref{lem:taut} and~\ref{lem:sus} yield
\[
 \langle\gamma,z\rangle=p_L[z],\qquad
 \langle\beta,z\rangle=\epsilon_{\rm rel}(A_L)_\Q\,p_L[z].
\]
The two minus signs in the second calculation come from the Hom
conversion and complementation. This calculation precedes any
comparison of the two classes. Choose a rational cycle $z_*$ over
$F_*$ lifting the image of a generator $e_K$ of $\mathcal K(F_*)$
through the surjection $p_{F_*}$.
The map evaluating at $z_*$ is nonzero on $\gamma$, hence injective
on the line of Proposition~\ref{prop:skel}. By Lemma~\ref{lem:minus3}
it gives $\beta=\epsilon_{\rm rel}\epsilon_*\gamma$ on this skeleton.
Evaluating this equality over $F$ gives
\[
 \epsilon_{\rm rel}(A_F)_\Q p_F[z]
    =\epsilon_{\rm rel}\epsilon_* p_F[z]
\]
for every three-cycle $z$. Cancel the common sign and use
surjectivity of $p_F$ to obtain $(A_F)_\Q=\epsilon_*\,\mathrm{id}$.
The injection $\mathcal K(F)\hookrightarrow\mathcal K(F)_\Q$
then gives the integral assertion. The sign is fixed by the same nonzero
group at $F_*$ whenever the diagram is enlarged. No embedding
between these two test fields is used.
\end{proof}

This proof uses the universal line to compare fields of different
characteristics. Over number fields alone a second comparison is
available, because all the relevant embeddings have the same
complex target.

\subsection{A shorter route for number fields}
The volume class supplies a single real proportionality factor
for every embedding. The rank-one calculation will determine its
absolute value, and the regulator theorem will then recover the
endomorphism on the whole torsion-free group.

\begin{proposition}\label{prop:borel}
For every number field $F$, the composite $A_F$ is multiplication
by $\epsilon_*$. This conclusion also follows from
Lemma~\ref{lem:minus3} and the ordered homology comparison of
Lemma~\ref{lem:sus}, without the coefficient complex.
\end{proposition}
\begin{proof}
Use the Borel coordinate $r_{{\rm B},\sigma}=2r_\sigma$
\cite[Thm.~10.9]{BurgosReg}, fixing orientation once.
We first obtain an unspecified real constant $\lambda_{\rm vol}$, common to
all $F,\sigma$, such that
\begin{equation}\label{eq:propvol}
  r_{{\rm B},\sigma}(z)=\lambda_{\rm vol} D_\sigma(s_F z)
  \qquad(z\in\mathcal K(F)_\Q).
\end{equation}
To see uniformity, restrict the stable continuous Borel class
\cite{BorReg,BorelErr} to $\mathrm{SL}_2(\mathbb C)$ before pulling it
back along $\sigma$. Its continuous third cohomology with real
coefficients is a line generated by the signed hyperbolic volume
class. Indeed van Est identifies it with invariant forms on the
symmetric space $\mathbb H^3$ in degree three. Its invariant
three-forms are multiples of volume and there is no nonzero invariant
two-form \cite{VanEst,DupontVolume}, \cite[Thm.~6.9]{BurgosReg}. See also \cite[\S1]{BBI} for
the volume class on $\mathrm{PSL}_2(\mathbb C)$. Pullback through
the finite central cover preserves continuous cohomology over
$\mathbb R$ by averaging. Integrating on straight
simplices based at one interior point $a$ represents this class.

Pass to the discrete group so that the cochains may also use the
ideal point $\xi_0$ corresponding to the first-column line.
Write $\operatorname{Vol}$ for the signed straight volume and
$V_b(g_0,\ldots,g_3)=\operatorname{Vol}(g_0b,\ldots,g_3b)$ for
$b=a,\xi_0$. The prism identity gives
$V_{\xi_0}-V_a=\delta H_{\rm pr}$, where
\[
 H_{\rm pr}(g_0,g_1,g_2)=\sum_{j=0}^2(-1)^j
 \operatorname{Vol}(g_0a,\ldots,g_ja,g_j\xi_0,\ldots,g_2\xi_0).
\]
Indeed the alternating face sum on five vertices is zero by Stokes
for interior vertices. To justify the limit with mixed vertices,
use the Klein ball and apply $u\mapsto t u$ to all five vertices
at once, with $0<t<1$. Each straight tetrahedron is a Euclidean
convex hull in this model. On a fixed nondegenerate hull the absolute
hyperbolic measure after this dilation has density
\[
 t^3(1-t^2|u|^2)^{-2}\,d^3u.
\]
Indeed the Klein metric has eigenvalues $(1-|u|^2)^{-1}$ twice
and $(1-|u|^2)^{-2}$ in the radial direction. The densities increase
to the hyperbolic density. Each limiting hull has finite volume.
Put one ideal vertex at infinity in upper half-space. The other
three vertices have bounded horizontal projections, and convex
vertical half-spaces confine the projection to their convex hull.
Write $r$ for the vertical coordinate in upper half-space. If the
projected triangle has Euclidean area $M$, the hyperbolic volume
above any height $R>0$ is at most $M\int_R^\infty r^{-3}\,dr=M/(2R^2)$. Treat each ideal end this
way. The remainder lies in a compact subset of hyperbolic space.
Monotone convergence gives the limit with the original orientation.
Coplanar and repeated vertices stay degenerate under the common
dilation. Passing to the limit in the five-point identity proves it
for mixed vertices. In the prism the inner faces then cancel in pairs.
On ordered distinct lines the ideal volume is the Bloch--Wigner
value of the cross-ratio up to a fixed orientation
\cite[\S10]{DupontVolume}, \cite[\S4]{D}. Inverting the coordinate
changes only this fixed sign.

For $z\in\mathcal K(F)_\Q$ choose a lift $h_z$ under $p_F$.
Let $i$ be the stable inclusion of the special linear group into the
general linear group. The Borel class pairs with $i_*\mathrm{st}(h_z)$
after extension by $\sigma$, by its definition on the Hurewicz image.
The Milnor part is torsion. Represent $h_z$ by a generic cycle
$\sum_j n_j y_j$. By Lemma~\ref{lem:sus} the ideal cocycle pairs
with this cycle to give
\[
 \pm\sum_j n_jD\big(\sigma(1-u(y_j))\big)=\pm D_\sigma(s_Fz)
\]
with the same orientation sign for all the terms. The single scalar
on the Lie group therefore gives \eqref{eq:propvol}. This argument
uses only the bar resolution and the homology assertions of that
lemma.

At $F_*$ recall that $d=D(\xi)>0$ and take $z=P_{F_*}x_*$. Since $s_{F_*}z=\epsilon_*x_*$,
\eqref{eq:forward} and \eqref{eq:propvol} imply
$\eta\,2d/\pi=\lambda_{\rm vol}\epsilon_*\,2d$. Here
$s_{F_*}P_{F_*}=\epsilon_*\,\mathrm{id}$ follows by conjugating the
identity of Lemma~\ref{lem:minus3} by $s_{F_*}$. Since $d>0$ we get
$\lambda_{\rm vol}=\eta\epsilon_*/\pi$. Thus for each complex place
\[
 r_{{\rm B},\sigma}(A_F z)
   =\frac{\eta}{\pi}D_\sigma(s_Fz)
   =\epsilon_*\lambda_{\rm vol}D_\sigma(s_Fz)
   =\epsilon_* r_{{\rm B},\sigma}(z).
\]
The tuple over all complex places has torsion kernel
by \cite[Thm.~2.1]{D}, so the equality descends to the asserted integral identity. For a totally
real field the group is zero. Composing with $(q_Fs_F)^{-1}$
gives the prescribed isomorphism for number fields.
\end{proof}

The last argument proves the number-field case independently of
the universal line. The prism comparison will also be used in
Appendix~\ref{sec:sign}, where the order and orientation of the
tetrahedron are fixed. We turn first to a separate question about
the product comparison in Section~\ref{sec:prod}.

\section{Equality of product values at a fixed set of punctures}\label{sec:fixed}
The Laurent argument in Section~\ref{sec:prod} allows the right-hand
unit itself to be added as a puncture. To keep the original $S$, we
vary the punctures subject to their multiplicative relations instead.
The auxiliary base will be chosen so that every new Laurent term in
the possible error extends from the endpoints to the open line.

Throughout this appendix $K_j$ denotes $K_j\otimes\Q$. For a finite
$S\subset F^\flat$ use $U_S$ and $Z_0$ from Section~\ref{sec:main}.
The coordinate $w=1/(t-1)$ sends the ordered endpoints to $-1,0$.
For a marked pair $(Y,Z)$ write $\partial^{\rm end}$ for the connecting map
$K_{j+1}(Z)\to K_j(Y,Z)$, with the pair and degree specified by
its source and target.

\begin{proposition}\label{prop:fixed}
Let $F$ be any field and $S\subset F\setminus\{0,1\}$ finite.
Use the same homotopy fibre, right multiplication and suspension
conventions for the cone product $\Pi$ and diagram product $\Pi'$ of
Section~\ref{sec:prod}. For every $\xi\in K_1(U_S,Z_0)$ and
$z\in F^\times$,
\[
               \Pi(\xi,[z]_1)=\Pi'(\xi,[z]_1)\quad\text{in }K_2(U_S,Z_0).
\]
More generally, the same equality on $(U_S,Z_0)$ over $F$ holds
for the specializations of two biadditive pairings
\[
 K_1(Y,Z)\times K_1(B)\longrightarrow K_2(Y,Z)
\]
on regular affine opens $Y\subset\mathbb A^1_B$ with the two
disjoint sections $Z$ at $-1,0$ over regular noetherian rings $B$
of finite dimension. Assume naturality under base change between
these pairs, agreement with the absolute product on unit classes
after forgetting relativity, and agreement on endpoint boundaries
for the given pair over $F$.
\end{proposition}
\begin{proof}
\emph{The boundary term.}
The two products are available for an affine open with two disjoint
sections over a regular affine base. We only need the regular
finite-dimensional noetherian schemes appearing below. For $\Pi$ take
the external product in pointed sheaves and pull back by the graph
of the structure map. Only the given pair and its base need to be
compared with Quillen groups in this operation.
For $\Pi'$ take the fibre of the tensor pairing on the restriction
diagram. The construction before truncation is available on these
extra diagrams, even if an open is outside the tower category of
Section~\ref{sec:ordinary}. More explicitly, enlarge the indexing category for the binary
operation to include the auxiliary principal opens, the sections and
the specialization maps. Restriction of the tensor pairing to the
original diagrams gives the same product on homotopy fibres by the
homotopy of diagrams in Section~\ref{sec:ordinary}. On these extra
opens we only use agreement on products of absolute units. Such units
come from free rank-one automorphisms, so the two absolute products
agree by restriction to free modules and naturality
\cite[IV, Cor.~4.6.1]{We}. The natural comparison with the cone model is the one in
\cite[pp.~200--202, (3)--(6), Lemma~2.1 and the paragraph following it]{deJeuPairs}.

For $b=(b_0,b_\infty)\in K_2(F)^2$, both products on $\partial^{\rm end} b$ give
\[
 \Pi(\partial^{\rm end} b,[z]_1)=\partial^{\rm end}(b_0\cup[z]_1,b_\infty\cup[z]_1)
               =\Pi'(\partial^{\rm end} b,[z]_1).
\]
To see the sign, represent $\partial^{\rm end}$ by inclusion of the loop on the
endpoint space into the fibre, with its loop parameter first. The
right product carries this loop to the endpoint product loop, keeping
that parameter first. In the cone model this is the collapse to the
suspension followed by the same pairing, since smashing the cone with
the second input commutes with the collapse. In the diagram model it
is the restriction to the loop term of the fibre. The absolute
$K_2(F)\times K_1(F)$ products agree by
\cite[IV, Thm.~4.6 and Cor.~4.6.1]{We}, since projectives over the
field are free. This verifies the extra boundary condition.
Write $\Delta_{\rm prod}=\Pi-\Pi'$. The relevant exact segment is
\[
 K_2(U_S)\longrightarrow K_2(F)^2\xrightarrow{\partial^{\rm end}}K_1(U_S,Z_0)
 \longrightarrow K_1(U_S)\longrightarrow K_1(F)^2.
\]
Two lifts of the same absolute class differ by an element of
$\operatorname{im}\partial^{\rm end}$, on which $\Delta_{\rm prod}(-,[z]_1)=0$. This proves the
case of zero absolute image, including $S=\varnothing$.

\emph{Lifting the unit relation.}
The splitting by the functions $g_a$ gives the absolute image as
$\sum_{a\in S}m_a[g_a]_1$. There is no constant summand by evaluation
at infinity. The other evaluation gives $\sum m_a[a]_1=0$ in
$F^\times\otimes\Q$. Choose a positive integer $m$ clearing the denominators of the
$m_a$. The unit $u_0=\prod a^{m m_a}$ maps to zero in the
rationalization, hence has some finite order $n$. Set $N=mn$ and
$k_a=N m_a$. We now have a literal equality in $F^\times$,
\[
 \prod_{a\in S} a^{k_a}=u_0^n=1,\qquad k_a\in\Z.
\]
This scales the given relative class by $N$. We keep track of
this integer because the final division is a rational step.

Let $\Gamma=\langle S\rangle\subset F^\times$. Split this finitely
generated abelian group as its finite torsion subgroup $\mu$ times
a free group on $b_1,\ldots,b_d$. Put $k$ equal to the prime field
with $\mu$ adjoined. It is finite or a number field, hence
$K_2(k)=0$ rationally \cite[IV, Cor.~1.13 and Thm.~1.18]{We}.
Over $\mathcal R=k[X_1^{\pm1},\ldots,X_d^{\pm1}]$ use the homomorphism
\[
 \Gamma\longrightarrow \mathcal R^\times,\qquad
 \zeta\prod_j b_j^{n_j}\longmapsto \zeta\prod_j X_j^{n_j}.
\]
Denote the image of $a$ by $A_a$. Thus $\prod A_a^{k_a}=1$,
and \emph{each} $X_j$ is a product of integral powers of the $A_a$,
since $b_j$ belongs to the subgroup generated by $S$.

Consider the regular affine open and its two sections
\[
 G_a=1+(1-A_a)w,\qquad
 Y^*=\operatorname{Spec}\mathcal R[w,(\textstyle\prod_a G_a)^{-1}],
 \qquad Z^*=\{-1,0\}.
\]
The two values of $G_a$ are $A_a,1$. Indeed
$G_a(-1)=A_a$ and $G_a(0)=1$, so neither section meets the
removed zero locus. The coordinate ring is a localization of the
regular polynomial ring $\mathcal R[w]$. Specializing $X_j\mapsto b_j$
gives precisely the original pair. No differences $A_a-A_{a'}$ or
$1-A_a$ are inverted on the base. Collisions in other fibres cause
no problem, since only pullbacks on the principal open are used.
The unit $\prod_a G_a^{k_a}$ has both endpoint values one.
By exactness its class has a relative lift $\xi^*$ over $\mathcal R$.
If $s$ denotes specialization at
$X_j=b_j$, then $s^*\xi^*-N\xi$ is an endpoint boundary by the
displayed exact sequence. In particular
\[
 \Delta_{\rm prod}(s^*\xi^*,[z]_1)=N\Delta_{\rm prod}(\xi,[z]_1).
\]
Here the lift has absolute image
$[\prod_a G_a^{k_a}]_1$. Under $s$ this becomes
$\sum k_a[g_a]_1$, which is precisely the absolute image of $N\xi$.
Only the endpoint term can depend on the choice of lift, and the
first step has already removed that ambiguity.

\emph{Eliminating the possible difference.}
Adjoin one independent Laurent variable, $\mathcal R'=\mathcal R[Z^{\pm1}]$.
On $\xi^*_{\mathcal R'}$ and $[Z]_1$ the difference has zero absolute image
because the inputs there are units. Hence it is
$\partial^{\rm end}_{\mathcal R'}(c_0,c_\infty)$ for $c_i\in K_3(\mathcal R')$. The
fundamental theorem for regular Laurent rings \cite[V, Cor.~6.3.1]{We}
first gives
\[
 K_3(\mathcal R')=K_3(\mathcal R)\oplus[Z]_1\cup K_2(\mathcal R).
\]
Put $\mathcal R_0=k$. For $\mathcal R_j=k[X_1^{\pm1},\ldots,X_j^{\pm1}]$ it gives
$K_2(\mathcal R_j)=K_2(\mathcal R_{j-1})\oplus[X_j]_1\cup K_1(\mathcal R_{j-1})$.
Since $K_2(k)=0$ rationally, every term in the new summand of
$K_3(\mathcal R')$ is a sum of $[X_j]_1\cup h$, $h\in K_2(\mathcal R')$, after
commuting $[Z]_1$ past $[X_j]_1$ and absorbing the minus sign in $h$.
Each $[X_j]_1$ is an integral linear combination of the $[A_a]_1$.
For $h\in K_2(\mathcal R')$ the class $[G_a]_1\cup h$ on the open restricts
to $([A_a]_1\cup h,0)$. Subtract it from the corresponding diagonal
class to obtain $(0,[A_a]_1\cup h)$. Both endpoint contributions
of the new Laurent summand therefore extend.

For $B=\mathcal R,\mathcal R'$ set
$C_3(B)=\operatorname{coker}(K_3(Y^*_B)\to K_3(B)^2)$, where the
subscript denotes base change. The inclusion $i:\mathcal R\to \mathcal R'$ now
induces a surjection $C_3(\mathcal R)\to C_3(\mathcal R')$, and evaluation at $Z=1$
is a left inverse. Thus these maps are inverse isomorphisms.
The connecting map induces a natural injection
$\bar\partial^{\rm end}_B:C_3(B)\hookrightarrow K_2(Y^*_B,Z^*_B)$.
If $\bar c$ denotes the image of $(c_0,c_\infty)$, then
\[
 \bar\partial^{\rm end}_{\mathcal R}(\operatorname{ev}_1\bar c)
 =\operatorname{ev}_1\bar\partial^{\rm end}_{\mathcal R'}(\bar c)
 =\Delta_{\rm prod}(\xi^*,[1]_1)=0.
\]
It follows first that $\operatorname{ev}_1\bar c=0$, and then that
$\bar c=0$. We only need injectivity of evaluation on the endpoint
cokernel. No such assertion on the full relative group is required.
Specializing $X_j=b_j$ and $Z=z$,
using the boundary step and dividing by the scaling integer proves
the assertion. For $d=0$ the new summand is zero from the outset.
This proves Proposition~\ref{mc}.
\end{proof}

This argument detects precisely the part of the difference supported
at the endpoints. It also gives a way to compute what is left of the
endpoint group on the auxiliary line.

\subsection{The surviving endpoint term}
The proof only used stability of an endpoint cokernel under one
Laurent extension. We can identify that cokernel explicitly, which
explains why it was necessary to test the difference at $Z=1$.
Both arrows
\[
 K_3(k)\longrightarrow C_3(\mathcal R)\longrightarrow C_3(\mathcal R')
\]
are isomorphisms, where the first sends $h$ to $\overline{(h,0)}$
and the second is induced by inclusion. To see surjectivity, iterate the Laurent splitting
in degree three for $\mathcal R$ itself. This gives
\[
 K_3(\mathcal R)=K_3(k)+\sum_{j=1}^d [X_j]_1\cup K_2(\mathcal R).
\]
As above, each summand involving $X_j$ extends at either endpoint
using the $G_a$. The surviving constant pair $(u,v)$ has the same
class as $(u-v,0)$ since $(v,v)$ extends. This proves surjectivity.
Set all $X_j=1$ and $Z=1$. The factors become $1+(1-\zeta_a)w$ with
$\zeta_a\in\mu$. Discard constant factors and repetitions. The puncture
splitting over $k$ gives only diagonal restrictions in degree three
since $K_2(k)=0$ rationally. Endpoint subtraction on this fibre thus
returns $h$ and splits the composite. This calculation concerns the
auxiliary pair. The product assertion concerns rational values with
a constant unit and does not imply uniqueness of relative lifts or
endpoint surjectivity at fixed $S$.

\subsection{An endpoint class lost on enlarging the puncture set}
The preceding calculation used a base tailored to the multiplicative
relations of $S$. Over the original field, an endpoint class can
survive even when all its images used in the main comparison vanish.
With all groups rationalized, exactness and the puncture splitting
give an injection
\[
 K_3(F)\Big/\sum_{a\in S}[a]_1\cup K_2(F)
   \longrightarrow K_2(U_S,Z_0),\qquad
 \bar h\longmapsto\partial^{\rm end}(h,0).
\]
Indeed the restrictions of constants are diagonal, and $[g_a]_1\cup b$
restricts to $([a]_1\cup b,0)$. These exhaust the endpoint image.
For $F=\Q(x,y,z)$ and $S=\{2,3,6\}$ the unit $g_2g_3/g_6$
is one at both endpoints. In this same example the class
$\partial^{\rm end}(\{x,y,z\},0)$ is nonzero. Apply successively the residues
at $x=0,y=0,z=0$ to its representative in $K_3(F)$.
They give $\pm1$ in $K_0(\Q)_\Q$ by the projection formula.
On every $[a]_1\cup K_2(F)$ with $a\in S$ the first two residues leave
a multiple of the constant $[a]_1$, so the third is zero.
Yet $\lambda_{F,S}$ kills this boundary by Lemma~\ref{lem:olambda},
and deleting $x$ as an additional puncture kills the boundary itself.
Indeed $[g_x]_1\cup\{y,z\}$ then restricts to
$(\{x,y,z\},0)$ at the marked ends.
Thus a decomposable endpoint error can survive at fixed $S$ in
principle. Proposition~\ref{prop:fixed} rules it out for the product
difference by using the multiplicative relations of the actual
punctures.

The example separates the two roles of the comparison. Descent to
the quotient identifies the relative map in Theorem~\ref{ma},
whereas the auxiliary Laurent calculation proves
Proposition~\ref{mc} before taking that quotient. Neither calculation
chooses an orientation for the relative map. We turn to that choice
in the last appendix.

\section{Fixing the sign with ordered simplices}\label{sec:sign}
In Section~\ref{sec:end} we determined the composite up to a
sign shared by all fields. To fix that sign, we first compare two
quantities that involve only the absolute theory. One is the
regulator of a $K$-class. The other is the signed volume of the
ordered projective simplices representing its image under Suslin's
map. A change in vertex order affects the second quantity, so both
sides must be evaluated on the same ordered chain.

In this appendix the regulator takes values in $i\mathbb R=\mathbb R(1)$.
Only at the end do we take its coefficient on $2\pi i$. We use the
Beilinson Chern character with the simplicial conventions of
\cite[\S\S4.1--4.4]{Tamme}. In weight two the factor $(-1)^n$
discussed at the end of that proof is $+1$.
Keep the projective order $(0,\infty,1,a)\mapsto[a]$ of
Lemma~\ref{lem:sus}. We determine the sign of the relative map by
requiring the normalization of \cite[Thm.~3.4(iii) and Thm.~3.25]{D}
in this Chern character coordinate,
\begin{equation}\label{eq:positivepsi}
   \operatorname{reg}^{T}_{2,\sigma}(P_F b)=i D_\sigma(b).
\end{equation}
This requirement amounts to choosing $\eta=+1$ in \eqref{eq:forward}. We verify both
existence and uniqueness of this choice below, without guessing the
sign of a particular chain-level suspension.

The following equality supplies the absolute comparison. Its
right-hand side uses the embedding on all symbols of a cycle
before summing the dilogarithms.

\begin{proposition}\label{prop:sign}
For every number field $F$, embedding $\sigma:F\hookrightarrow\mathbb C$
and $z\in\mathcal K(F)_\Q$ one has
\[
 \operatorname{reg}^{T}_{2,\sigma}(z)=iD_\sigma(s_F z).
\]
Here the maps are extended rationally. Consequently
$\epsilon=+1$ in Theorem~\ref{ma} under \eqref{eq:positivepsi}.
\end{proposition}
\begin{proof}
\emph{The class on the bar construction.}
Let $G=\mathrm{SL}_2(\mathbb C)$, write $G^\delta$ for this group
with the discrete topology and let $\mathrm{Bo}_2$ denote the
stable Borel class in Tamme's convention. Restrict the class
$\frac12\mathrm{Bo}_2$ to $G^\delta$ by the standard block inclusion.
In the stable range the Borel class pairs with the ordinary
Hurewicz image to give twice the Beilinson regulator
\cite[Defs.~4.1--4.2 and Thm.~4.3]{Tamme}. Restrict the class along
$g\mapsto\operatorname{diag}(g,1,\ldots,1)$ before pairing with
a cycle in rank two. This uses neither homological stability in
rank two nor a factorial rescaling of the Hurewicz map.
The target projection $\mathbb C/\mathbb R(2)\to i\mathbb R$
is the imaginary component, as in \cite[(1.1)]{BDG} for $r=-1$. Put $\theta=g^{-1}dg$ and
$\pi_{\rm im}(z)=(z-\bar z)/2$. For the map
\[
 \rho:G^\delta\backslash S^\infty_\bullet(G)\longrightarrow B_\bullet G^\delta,
 \qquad s\longmapsto (g_0^{-1}g_1,\ldots,g_{n-1}^{-1}g_n),
 \quad g_j=s(e_j),
\]
where $S^\infty_\bullet$ denotes smooth singular simplices,
the pullback class is represented by integrating
\begin{equation}\label{eq:tam}
        \omega=-\tfrac16\pi_{\rm im}\operatorname{tr}(\theta^3).
\end{equation}
This follows by block restriction from \cite[Prop.~4.7, Lemma~4.8
and the formula immediately following it]{Tamme}.
In fact the coefficient for $\frac12\mathrm{Bo}_n$ there is
$-(n-1)!/(2n-1)!$, hence $-1/6$ at $n=2$. The identity block makes
zero contribution to the trace. Products of forms include the wedge
product, with the full alternating sum and no further factorial.

The formula for the pullback determines the original class only
if the pullback detects it. Here $\rho^*$ is injective in degree three with coefficients in
$i\mathbb R$. Indeed the augmented smooth singular chains of $G$
are exact through degree two, since $G$ retracts onto
$\mathrm{SU}(2)\simeq S^3$. Use real chains and lift the augmentation
from the free homogeneous bar resolution into these chains equivariantly
through degree three. At stage $j$ the required images bound by
exactness in degree $j-1$. The composite with the vertex map is
equivariantly chain homotopic to the identity through degree three
by freeness and exactness of the bar resolution, using its fourth
term for the last homotopy. After coinvariants this lifts every
bar three-cycle to a cycle whose vertex image represents the original
class. For clarity, if $q$ is the vertex map, $j$ the lift and $z$ a bar
three-cycle after coinvariants, then $\partial jz=j\partial z=0$
and $qjz-z=\partial H_{\rm bar}z$ for the homotopy $H_{\rm bar}$. This proves
surjectivity on third homology and hence injectivity on cohomology
over $\mathbb R$. No vanishing of $H_3(G)$ is used.

\emph{The invariant form.}
We now pass from the form on the group to one on the symmetric
space. Tracking the primitive in this passage keeps the calculation
valid after taking the discrete quotient.
Set $\Theta=\theta^\dagger=d(g^\dagger)(g^\dagger)^{-1}$, with $\dagger$
denoting conjugate transpose. Then $d\theta=-\theta^2$, $d\Theta=\Theta^2$,
and $\operatorname{tr}(\Theta^3)=-\overline{\operatorname{tr}(\theta^3)}$
by reversal of the three one-forms. The two pure cubes have
combined trace $2\pi_{\rm im}\operatorname{tr}(\theta^3)$.
Under the trace the three cyclic positions of the lone factor
in each mixed term have equal sign, since a one-form crosses
two other one-forms in a cyclic shift. Graded cyclicity gives
\[
 -\tfrac1{12}\operatorname{tr}((\theta+\Theta)^3)
 =\omega+\tfrac14 d\operatorname{tr}(\theta\wedge \Theta),
 \qquad d\operatorname{tr}(\theta\wedge \Theta)
 =-\operatorname{tr}(\theta^2 \Theta+\theta \Theta^2).
\]
The primitive is invariant under left translations, so Stokes gives
a coboundary on the quotient of smooth simplices. The form on the
left descends to $G/\mathrm{SU}(2)$ since
for $\mathcal H=gg^\dagger$ we have
\[
 d\mathcal H=g(\theta+\Theta)g^\dagger,\qquad
 \operatorname{tr}((\mathcal H^{-1}d\mathcal H)^3)
 =\operatorname{tr}((\theta+\Theta)^3).
\]
Indeed the two matrix one-forms are conjugate by $g^\dagger$.
The first expression inside the trace depends only on $\mathcal H$.
Use upper half-space coordinates
\[
 \mathcal H=\frac1r\begin{pmatrix}r^2+|w|^2&w\\\bar w&1\end{pmatrix},
 \qquad w=x+iy,\qquad r>0 .
\]
At $(0,0,1)$ the three derivatives in order are
\[
 E_x=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 E_y=\begin{pmatrix}0&i\\-i&0\end{pmatrix},\qquad
 E_r=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Here $[E_y,E_r]=-2iE_x$ and $E_x^2=1$. Cyclically grouping the
six alternating terms gives
\[
 \operatorname{Alt}\operatorname{tr}(E_xE_yE_r)
 =3\operatorname{tr}(E_x[E_y,E_r])=-12i.
\]
The coefficient $-1/12$ thus gives $+i$ at the base point.
On the transitive space $G/\mathrm{SU}(2)$ an invariant
three-form is determined at one point. The hyperbolic volume
form for the metric $(dx^2+dy^2+dr^2)/r^2$ has coefficient one at
that point, so the descended form is $+i\,dx\wedge dy\wedge dr/r^3$.

Project each smooth simplex to upper half-space and straighten it
with its vertices in the given order. On the hyperboloid use the
normalized barycentric sum of the future unit vectors. This respects
faces and the group action. The projectivization of that sum in the Klein model is a
positive reweighting of the barycentric coordinates. More explicitly,
if the time components are $t_j>0$, the new coordinates of a point
with barycentric weights $s_j$ are $s_jt_j/\sum_k s_kt_k$.
Replacing each $t_j$ by its reciprocal gives the inverse. Varying
each weight from $1$ to $t_j$ through positive numbers preserves
orientation. Thus the integral counts a nondegenerate straight
simplex once, and a degenerate simplex contributes zero.
The pointwise geodesic homotopy gives
a prism between the projected and straight simplices. Stokes therefore
identifies the pulled back class with $\rho^*$ of $i$ times the
interior signed volume cocycle. By injectivity the equality holds on
the bar construction. The mixed-vertex prism of
Proposition~\ref{prop:borel} replaces the interior point by the ideal
first-column line. Only that prism argument is needed here.

\emph{The ordered boundary.}
It remains to orient the ideal tetrahedron. An unsigned volume
formula alone would leave both signs possible.
The boundary coordinate for a column is its top entry divided by
its bottom entry. The fractional linear transformation in
Lemma~\ref{lem:sus} is orientation preserving on hyperbolic space
and takes a generic tuple to $(0,\infty,1,a)$ with
$a=\Delta_{03}\Delta_{12}/(\Delta_{02}\Delta_{13})=1-u$.
For the magnitude of the ideal volume use
\cite[Ch.~10, display preceding (10.9)]{DupontVolume}. That display
puts $\infty$ first and uses its own orientation. To determine the sign in our
coordinates, pass to the Klein ball by
\[
 (x,y,r)\longmapsto
 \frac{(2x,2y,|w|^2+r^2-1)}{|w|^2+r^2+1}.
\]
The differential at the base point is the identity. For the
boundary map $v$, the first three vertices are $(0,0,-1)$,
$(0,0,1)$ and $(1,0,0)$. Thus the cross product of the first two
ordered edges out of $v(0)$ is $(0,2,0)$. Its scalar product with
the last edge gives
\[
 \det\big(v(\infty)-v(0),v(1)-v(0),v(a)-v(0)\big)
      =\frac{4\operatorname{Im}a}{1+|a|^2}.
\]
For nonreal $a$ the determinant is nonzero, so the absolute
volume formula gives $|D(a)|>0$. The function is continuous on
each half-plane and $D(i)=\sum_{m\ge0}(-1)^m/(2m+1)^2>0$.
Complex conjugation negates $D$, so its sign is the sign of
$\operatorname{Im}a$. For real $a$ both quantities vanish.
This gives $+iD(a)$, including the sign. Interchanging the first
two vertices reverses it. In particular one must keep track of the
vertex order when using the volume formula.

\emph{Comparison on the same cycle.}
Let $F$ be a number field and $z\in\mathcal K(F)_\Q$.
Take a generic rational three-cycle representing a lift $h$
under $p_F$ from Lemma~\ref{lem:sus}. For each embedding $\sigma$,
its image in $G^\delta$ has the same ordered projective vertices
after applying $\sigma$. By the Hurewicz computation of that lemma,
the stable class pairs with this cycle to give the regulator of $z$.
The possible Milnor component is torsion over $F$.
The signed volume calculation and Lemma~\ref{lem:sus} now give
\[
 \operatorname{reg}^{T}_{2,\sigma}(z)
  = i\sum_j n_jD\big(\sigma(1-u(y_j))\big)
  = iD_\sigma(s_F z),\qquad h=\big[\textstyle\sum_j n_j y_j\big].
\]
This computation uses neither a relative class nor a choice of
sign for the relative map.

\emph{Choosing the relative normalization.}
We can finally bring in the relative operation. Start with either universal choice $P^0_F$ and let $\epsilon^0$
be its sign in Theorem~\ref{ma}. On number fields we may instead
use Proposition~\ref{prop:borel}, with its common sign $\epsilon_*$,
if we wish to avoid the coefficient complex. Since $s_F$ is an
isomorphism, in either argument $P^0_F=\epsilon^0 s_F^{-1}$ on
number fields with the corresponding sign. The formula just proved
gives
\[
 \operatorname{reg}^{T}_{2,\sigma}(P^0_F b)
       =\epsilon^0 iD_\sigma(b).
\]
Hence one of $P^0$ and $-P^0$ satisfies \eqref{eq:positivepsi}.
Only one can do so, since $D_\sigma(2[\xi])=2D(\xi)>0$ for the displayed
embedding in Lemma~\ref{lem:minus3}. For this nonvanishing test only the
cycle calculation and the sine series are needed.

For the chosen $P_F$ the two formulas also give directly
\[
 \big(\operatorname{reg}^{T}_{2,\sigma}(P_Fs_F z-z)\big)_\sigma=0 .
\]
Take one embedding in each complex pair. This full regulator has
torsion kernel before taking torsion-free quotients
\cite[Thm.~2.1]{D}, \cite[Thm.~4.3]{Tamme}. Thus $P_Fs_F z=z$
over $\Q$, and integrally since $\mathcal K(F)$ injects into
its rationalization. For a totally real field $\mathcal K(F)=0$.
In the Borel coordinate of \eqref{eq:propvol} corresponding to
$\operatorname{reg}^{T}$ one has $\lambda_{\rm vol}=1/\pi$.

Finally the group for $\Q(\sqrt{-3})$ is nonzero. Its identity
forces the single sign of Theorem~\ref{ma} to be $+1$ over every
infinite field. This proves Corollary~\ref{md}. Only the uniformity
step is used to pass from number fields to other characteristics.
\end{proof}

Two common choices of coordinates can obscure this orientation
calculation. Comparing them with the present order also clarifies
which part of the result depends on a choice.

\begin{remark}[Comparison of regulator conventions]
The classical result of Hain \cite[Thm.~3.1, Lemma~4.1 and
Thm.~4.2]{Hain} uses the order $(\lambda,1,0,\infty)$ and the
second Chern class in its proof. The fractional transformation
$w\mapsto(w-1)/(w-a)$ takes $(0,\infty,1,a)$ to
$(a^{-1},1,0,\infty)$. Thus $D(\lambda)=-D(a)$.
On the special linear group $c_1=0$ and
$\mathrm{ch}_2=(c_1^2-2c_2)/2=-c_2$. These two sign changes
explain the agreement. The direct computation above fixes our
conventions independently of this comparison.
\end{remark}

Changing a projective coordinate and changing the relative map have
different effects. We record the latter with all coordinates fixed.

\begin{remark}[Reversing the relative arrow]
Without \eqref{eq:positivepsi} the two choices of the relative
homomorphism in \cite[Rem.~3.34]{D} remain available. Keeping Suslin's
order and the regulator fixed, replacing $P_F$ by $-P_F$ gives
$\epsilon=-1$. The result specifies the map by its regulator convention.
It does not assign an intrinsic sign to an unspecified suspension.
\end{remark}

The comparison now gives a concrete procedure in either direction.
A relative Bloch class is recovered from a $K$-class by applying
Suslin's ordered projection and then imposing the modified relations.
In the reverse direction the original relative construction recovers
the $K$-class modulo torsion. Only the choice between the two signs
used a complex embedding. The two inverse maps so normalized work
over every infinite field.

\end{document}